\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[centertableaux]{ytableau}
\usepackage{lmodern,mathtools,amssymb,microtype,xcolor,tikz}
\usepackage[margin=1.12in]{geometry}
\usepackage[unicode,colorlinks,linkcolor=blue!55!black,
  citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{
  pdftitle={Finiteness of stretched Littlewood-Richardson polynomials with prescribed value at one},
  pdfauthor={Per Alexandersson},
  pdfsubject={An exposition of the Lean proof}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\defin}[1]{\relax\ifmmode\textcolor{blue!65!black}{#1}\else\textcolor{blue!65!black}{\emph{#1}}\fi}
\newcommand{\setC}{\mathbb C}
\newcommand{\setQ}{\mathbb Q}
\newcommand{\setZ}{\mathbb Z}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\SI}{\operatorname{SI}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\ghom}{\operatorname{hom}}
\newcommand{\schurS}{\mathrm{s}}
\newcommand{\lrdir}{AFPublic/StretchedLRFiniteness}
\newcommand{\rtdir}{AFPublic/Shared/RingTheory}
\newcommand{\revision}{1fd65885acfa9790c4ffee628ee10fa1a15afc7f}
\newcommand{\lean}[3]{\href{\repo/blob/\revision/#1\#L#2}%
  {{\small\texttt{\detokenize{#3}}}}}
\newcommand{\source}[1]{\par\smallskip\noindent{\small\raggedright\textit{Formal reference.} #1\par}\smallskip}
\newcommand{\repo}{https://github.com/PerAlexandersson/AFPublic}
\title[Stretched Littlewood--Richardson coefficients]{Finiteness of stretched
Littlewood--Richardson\\polynomials with prescribed value at one}
\author{Per Alexandersson}
\date{December 18, 2026}
\thanks{We used AI assistants to develop the argument, write the Lean
formalization and draft this exposition.}
\begin{document}
\begin{abstract}
Fix a nonnegative integer \(k\). We prove that only finitely many
stretched Littlewood--Richardson polynomials have value \(k\) at one.
The partitions may have arbitrarily many parts. For \(k>0\) we also
bound the dimension of the associated polytopes in terms of \(k\)
alone. We give an account of the proof formalized in Lean.
\end{abstract}
\maketitle

\section{The finiteness problem}\label{sec:intro}

How much can we learn about a polynomial from its value at one?
For partitions \(\lambda,\mu,\nu\), write
\(\defin{c^\nu_{\lambda,\mu}}\) for the Littlewood--Richardson (LR)
coefficient of \(\schurS_\nu\) in the product of Schur functions
\(\schurS_\lambda\schurS_\mu\). Multiplying each part by \(N\) gives
\[
  \defin{F_{\lambda,\mu}^{\nu}(N)}
  \coloneqq c^{N\nu}_{N\lambda,N\mu},\qquad N=1,2,\dotsc.
\]
E.~Rassart~\cite{Ras} proved that this function agrees with a
polynomial. R.~C.~King, C.~Tollu and F.~Toumazet~\cite[Conjecture~3.3]{KTT}
conjectured that its first value leaves only finitely many possibilities
for the entire polynomial. We prove this finiteness assertion.

\begin{theorem}\label{thm:main}
For every integer \(k\geq 0\), the set
\[
 \left\{P\in\setQ[X]\ \middle|\
 \begin{array}{l}
 P(1)=k,\ \text{and for some partitions }\lambda,\mu,\nu,\\
 P(N)=c^{N\nu}_{N\lambda,N\mu}\ \text{for every integer }N\geq1
 \end{array}\right\}
\]
is finite.
\end{theorem}

Both the sizes of the partitions and their numbers of parts may vary.
Even when \(k=1\) infinitely many triples occur, for instance
\(\lambda=\nu\) and \(\mu=\varnothing\). In this case the polynomial
is always the constant one.

Z.~Slonim~\cite[Theorem~1.1]{Slonim} also proves
Theorem~\ref{thm:main}. For \(k=3\) he proves the stronger result
that the only possibilities are \(2N+1\) and
\((N+1)(N+2)/2\)~\cite[Theorem~1.2]{Slonim}.
Our formalization concerns finiteness for general \(k\).

\begin{example}\label{ex:three}
Take \(\lambda=\mu=(2,1)\) and \(\nu=(3,2,1)\).
In English notation the skew diagram \(N\nu/N\lambda\) consists of
three disjoint rows of length \(N\). An LR tableau of content
\((2N,N)\) has only ones in the first row. If there are \(i\) twos
in the second row, there must be \(N-i\) twos in the third.
Every \(0\leq i\leq N\) works. Indeed, when we read each row from
right to left, starting at the top, the initial \(N\) ones account
for every two. For instance, at \(N=2\) we get
\[
 \begin{array}{ccc}
  \ytableaushort{\none\none\none\none11,\none\none11,22} &
  \ytableaushort{\none\none\none\none11,\none\none12,12} &
  \ytableaushort{\none\none\none\none11,\none\none22,11}\\[4pt]
  i=0 & i=1 & i=2 .
 \end{array}
\]
In general the single integer \(i\) determines the tableau, so
\(F(N)=N+1\).
\end{example}

The integer \(i\) in Example~\ref{ex:three} is a lattice coordinate
on an interval. In general we count lattice points in dilations of
a polytope. How many independent coordinates can we need if the
undilated polytope contains just \(k\) lattice points? A bound on
this number would suffice. As in the work of A.~Garber, I.~Pak
and Z.~Slonim on stretched Kostka polynomials~\cite{GPS}, a change
of coordinates then puts all facet normals in a fixed finite set.
We prove the resulting finiteness statement in Section~\ref{sec:compression}.

The difficulty is that we cannot read the dimension from the lattice
points at scale one. To bound it we compare two ways to stretch.
We may repeat every column \(N\) times, as in the definition of \(F\),
or repeat every row \(N\) times. Transposing all three diagrams
interchanges these operations and preserves \(k\).
Example~\ref{ex:five} gives degrees three and four for the same
value \(k=5\).

Section~\ref{sec:quiver} expresses both counts in terms of one
determinant on a quiver. The coefficient \(k\) is the smallest
number of products of a function of one argument and a function
of the other needed to express this determinant. In the reduced
problem we can bound the \emph{smaller} of the two degrees
(Proposition~\ref{prop:min}). Section~\ref{sec:transfer} explains
why this suffices even when the degree we seek is the larger one.
For the induction, one can then go directly to Section~\ref{sec:finish}.

For the proof of Proposition~\ref{prop:min} we mark one solution
of a finite enumerative problem. Each other solution gives a pair
of flags, as in Figure~\ref{fig:flags}. Large degrees would give
many independent differential forms on \emph{both} flag spaces.
Sections~\ref{sec:scalar}--\ref{sec:curves} prove this implication
by following a column of an adjugate matrix as its coefficients vary.
In Section~\ref{sec:trace} we sum products of the forms over the
other solutions. These sums vanish. The resulting differential
equations bound the number of independent forms on at least one
of the two flag spaces.

For a first look at the geometry, Example~\ref{ex:eigenlines}
shows how the solutions can be permuted. Readers familiar with
Hodge symmetry can take a shorter route from
Section~\ref{sec:hodge} to Section~\ref{sec:passage}.
In Section~\ref{sec:rankone} we work out the final estimate in
rank one by polynomial interpolation. These two supplementary
arguments are specific to this exposition.

We give proofs of the main comparisons and use several auxiliary
theorems from the formalization~\cite{Lean}. For the longer inputs,
including the quiver reductions and the ramification calculation,
we describe the argument and give references to the checked proofs.

\section{Finitely many polytopes in bounded dimension}\label{sec:compression}

Pad the partitions by zeros to length \(r\). For \(0\leq i\leq r\) and
\(1\leq j\leq r\), let \(x_{ij}\) be the length of row \(j\) after
we have added to \(\lambda\) all boxes with entries at most \(i\).
Thus \(x_{0j}=\lambda_j\) and \(x_{rj}=\nu_j\).
Put \(\defin{y_{ij}}\coloneqq x_{ij}-x_{i-1,j}\) for \(i\geq1\).
We obtain the \defin{LR polytope} \(P\) by imposing the following
conditions on real arrays whenever the indices are in range.
\begin{align*}
 x_{ij}&\geq x_{i-1,j}\geq x_{i,j+1},
 &\sum_j y_{ij}&=\mu_i,\\
 \sum_{j\leq l}y_{i+1,j}&\leq\sum_{j<l}y_{ij}
 &&(1\leq i<r,\ 1\leq l\leq r).
\end{align*}
Fill each row with its prescribed letters in weakly increasing order.
The first inequalities say that boxes with the same letter form a
horizontal strip, so columns increase strictly. The last inequality tests the reading word just after
the \(i+1\)'s of row \(l\). Within a row, the excess of
\(i+1\)'s over \(i\)'s is largest at this point. Hence
\begin{equation}\label{eq:count}
 |NP\cap\setZ^{r(r+1)}|=F_{\lambda,\mu}^{\nu}(N).
\end{equation}
For Example~\ref{ex:three} the real version of the same calculation
gives the interval \([0,1]\).

The hive interpretation of these arrays lets us use bounded changes
of the entries. Such changes also occur in the connectedness theorem
of P.~B\"urgisser and C.~Ikenmeyer~\cite{BI}. We need a spanning
result for a vector space.
For an array \(v\) define
\[
 \defin{\Delta_{i,l}(v)}
  \coloneqq \sum_{j\leq l}v_{ij}-\sum_{j<l}v_{i-1,j}.
\]
\begin{lemma}\label{lem:moves}
The direction space of a nonempty LR polytope has a basis of integral
arrays \(v\) with \(|v_{ij}|\leq1\) and \(|\Delta_{i,l}(v)|\leq1\).
\end{lemma}
\source{\lean{AFPublic/Shared/SymmetricFunctions/LittlewoodRichardson/MoveSpanningProof.lean}%
{109}{SkewGT.lrMoveSpanning} in \cite{Lean}.}
The grid argument starts at a relative interior point. In the grid of
partial row sums, the defining inequalities compare sums at opposite
corners of elementary rhombi. A direction must preserve those that
are tight there. A descent on the sum
of the absolute edge differences of an integral direction expresses it
as a sum of bounded changes preserving those equalities. Clearing
denominators gives spanning over \(\setQ\), from which we select a basis.
Only the span is needed. The chosen columns need not generate the
integral lattice.

\begin{proposition}\label{prop:compression}
Fix \(k>0\) and \(D\). Up to translation by an integral point and a
linear change of coordinates carrying the lattice along, only finitely
many pairs consisting of an LR polytope of dimension at most \(D\)
and its affine lattice occur when the polytope contains \(k\) lattice
points.
\end{proposition}
\begin{proof}
Choose an integral point \(f\) and let \(V\) have the columns of
Lemma~\ref{lem:moves}. Write \(P=f+VZ\), where \(Z\) has dimension
\(d=\dim P\) and contains the origin. The lattice on \(Z\) is
\(\Lambda=\{z:Vz\text{ is integral}\}\). A nonsingular \(d\)-row
minor has absolute determinant \(h\) between \(1\) and \(d!\).
Thus \(\setZ^d\subseteq\Lambda\subseteq h^{-1}\setZ^d\).
There are only finitely many intermediate lattices.

The two interlacing inequalities change by at most two on each column.
The change in the left side minus the right side of the reading-word
inequality is \(\Delta_{i+1,l}(v)-\Delta_{i,l}(v)\), also bounded
by two. The equalities are constant. Consequently we can write
\(Z=\{z:Az\leq b\}\) with distinct rows of \(A\) in
\(\{-2,-1,0,1,2\}^d\) and \(b\) integral and nonnegative.

We bound the coordinates of \(Z\) by rounding multiples of a
point. Put \(\defin{B_d}\coloneqq(4d+1)^d\).
For any \(y\in\mathbb R^d\), consider the fractional parts of
\(0,y,2y,\ldots,B_d y\) coordinatewise. Divide the unit cube into
\(B_d\) half-open boxes of side \(1/(4d+1)\). Two of the multiples give fractional parts in
the same box. Subtracting, we find \(1\leq q\leq B_d\) and
\(z\in\setZ^d\) such that
\[
        |qy_i-z_i|<\frac{1}{4d+1},\qquad
        |a\cdot(qy-z)|<\frac12
\]
for every row \(a\) of \(A\), since \(\sum_i|a_i|\leq2d\).

Take \(x\in Z\) and apply this to \(y=x/(2kB_d)\).
We show that \(kz\in Z\). For any inequality \(a\cdot x\leq b_a\)
we have \(a\cdot(kz)\leq b_a\) if \(a\cdot z\leq0\). Otherwise \(a\cdot z\) is a
positive integer, so an error of less than half a unit gives
\[
       a\cdot z\leq 2q\,a\cdot y
           =\frac{q}{kB_d}\,a\cdot x\leq\frac{b_a}{k}.
\]
Thus \(0,z,\ldots,kz\) all belong to \(Z\cap\Lambda\).
There are only \(k\) lattice points, so \(z=0\). It follows that
\(|x_i|<2kB_d\) for each \(i\). Within this box every inequality
with \(b_a>4dkB_d\) is redundant. Only finitely many choices of
the remaining inequalities are possible.
\end{proof}
\source{\lean{AFPublic/Shared/Combinatorics/LatticePoints/SimultaneousRounding.lean}{63}{exists_rounding},
\lean{AFPublic/Shared/Combinatorics/LatticePoints/FixedNormals.lean}{48}{abs_lt_of_small_system}
and \lean{AFPublic/Shared/Combinatorics/LatticePoints/FixedNormals.lean}{109}{finite_cutSets}.}

For \(k>0\), the number of lattice points at level \(N\) grows on
the order of \(N^{\dim P}\), as one sees by using a box and a
smaller rational simplex in the compressed coordinates. We obtain
the equivalence
\begin{equation}\label{eq:equivalence}
 \text{finitely many stretching functions at }k
 \quad\Longleftrightarrow\quad
 \sup_{c^\nu_{\lambda,\mu}=k}\dim P<\infty .
\end{equation}
For the comparison of the two degrees in Section~\ref{sec:transfer}
we need to split off a summand at the same level for many different
polytopes. The dimension alone will determine this level.

\begin{lemma}\label{lem:subtract}
Let \(m=\bigl((4D+1)^D\bigr)!\).
For every LR polytope \(P\) of dimension at most
\(D\) containing a lattice point and every \(N\geq2m\), each lattice
point of \(NP\) is the sum of lattice points of \(mP\) and \((N-m)P\).
\end{lemma}
\begin{proof}
Use the coordinates \(P=f+VZ\) from Proposition~\ref{prop:compression}.
Write the given lattice point as \(Nf+Vx\), with \(x\in NZ\cap\Lambda\).
Apply the rounding argument to \(y=x/N\). As \(q\leq B_d\leq B_D\)
and \(m=B_D!\), we have \(q\mid m\). Put \(w=(m/q)z\in\setZ^d\subseteq\Lambda\).

For each row \(a\), put \(\sigma=b_a-a\cdot y\geq0\).
The integer \(qb_a-a\cdot z\) differs from \(q\sigma\) by less
than half a unit. Thus it is nonnegative, and if positive it is
at most \(2q\sigma\). Multiplying by \(m/q\) gives
\[
       0\leq mb_a-a\cdot w\leq 2m\sigma
           \leq N\sigma=Nb_a-a\cdot x .
\]
The lower bound gives \(w\in mZ\) and the upper bound gives
\(x-w\in(N-m)Z\). Both vectors belong to \(\Lambda\),
so \(mf+Vw\) is the desired lattice summand.
\end{proof}
\source{\lean{AFPublic/Shared/Combinatorics/LatticePoints/ConeRemainder.lean}{43}{subtract_of_bounded_normals}
and \lean{AFPublic/Shared/SymmetricFunctions/LittlewoodRichardson/ConeRemainder.lean}%
{39}{lrLevel_subtraction_of_dim_le}.}

\subsection{Two degrees already at five}

Transposition preserves the LR coefficient by the involution on
symmetric functions taking \(\schurS_\lambda\) to
\(\schurS_{\lambda'}\), where \(\lambda'\) is the conjugate partition.
It need not preserve the dimension of the LR polytope.

\begin{example}\label{ex:five}
Take \(\nu=(5,4,3,2,1)\), \(\lambda=(4,3,2,1)\) and \(\mu=(3,2)\).
The first two partitions are self-conjugate, and \(\mu'=(2,2,1)\).
As in Example~\ref{ex:three}, the skew diagram has disjoint rows.
At scale one the possible reading words for content \((3,2)\) are
\[
             11122,\quad11212,\quad11221,\quad12112,\quad12121 .
\]
Thus both coefficients are five.

To compute the dimensions, record the cumulative content after each
row. Let \(z^{(j)}_i\) count the \(i\)'s in the first \(j\) rows.
The reading-word condition and nonnegativity become
\[
 z^{(j)}_i\geq z^{(j-1)}_i\geq z^{(j)}_{i+1},\qquad
                   \sum_i z^{(j)}_i=jN .
\]
We take \(z^{(0)}=0\) and pad by zeros. Only the first \(j\)
entries can be nonzero. These constraints suffice
because the rows are disjoint, and differencing recovers all the
\(y_{ij}\). We display a point of each polytope at \(N=8\),
chosen to avoid fractions.
\[
\begin{array}{c|c|c}
 j & \mu=(3,2)&\mu'=(2,2,1)\\ \hline
 5 &(24,16,0,0,0)&(16,16,8,0,0)\\
 4 &(20,12,0,0)&(16,12,4,0)\\
 3 &(16,8,0)&(14,8,2)\\
 2 &(12,4)&(11,5)\\
 1 &(8)&(8)
\end{array}
\]
In the first column of patterns, the zeros propagate downwards.
Each of rows \(4,3,2\) has two unforced entries of prescribed sum.
In the second column, the repeated \(16\) and \(0\) force the two
outer entries of row \(4\). Row \(3\) now has three unforced entries.
After imposing the sums, the contributions of rows \(4,3,2\) are
\(1,2,1\). All interlacings except the forced equalities are strict
at the points displayed, so the counts give the actual dimensions.
Thus the two stretching polynomials have degrees \(3\) and \(4\).
\end{example}

\section{Two degrees for one coefficient}\label{sec:quiver}

\subsection{The determinant}
Our use of quivers rests on a symmetry. Multiplying a dimension
vector on one side of the pairing multiplies a weight on the other
side. This gives a way to study both stretching operations at once.

Let \(Q\) be a finite acyclic quiver, that is, a directed graph
without oriented cycles, possibly with parallel arrows. A representation \(U\) of
dimension vector \(s\) assigns \(\setC^{s_i}\) to vertex \(i\) and a
linear map \(U_\gamma\) to each arrow \(\gamma\). Write
\(\defin{\Rep(s)}\) for the corresponding affine space of matrices.
The \defin{Euler form} is
\[
  \defin{E(s,t)}\coloneqq
  \sum_i s_it_i-\sum_{\gamma:i\to j}s_it_j .
\]
For \(U\in\Rep(s)\) and \(W\in\Rep(t)\) the map
\begin{equation}\label{eq:diff}
 \defin{A(U,W)}\colon
 \bigoplus_i\Hom(U_i,W_i)\longrightarrow
 \bigoplus_{\gamma:i\to j}\Hom(U_i,W_j),\qquad
 f\longmapsto(W_\gamma f_i-f_jU_\gamma)_\gamma
\end{equation}
has kernel \(\Hom_Q(U,W)\) and cokernel \(\Ext^1_Q(U,W)\).
For the kernel, the equation \(W_\gamma f_i=f_jU_\gamma\) says
precisely that \(f\) commutes with the arrow maps. For the cokernel,
write an extension \(0\to W\to V\to U\to0\) in bases adapted to
\(W\). Its arrows have the form
\[
 V_\gamma=\begin{pmatrix}W_\gamma & Z_\gamma\\0 & U_\gamma\end{pmatrix}.
\]
The blocks \(Z_\gamma\) are arbitrary. Replacing the chosen lift
of \(u\in U_i\) by that lift plus \(f_i(u)\) changes the upper right
blocks by \(A(U,W)f\). Thus the cokernel records exactly the extension
classes. We call the elements of the image \defin{boundaries}.
Write \(\ghom(s,t)\) and \(\ext(s,t)\) for the respective dimensions
at a general pair. Their difference is \(E(s,t)\).

Here \defin{general} means that the parameters lie in a nonempty
Zariski open set. For the two dimensions above we can take the set
where a fixed minor of largest possible size with nonzero determinant
polynomial does not vanish.

When \(E(s,t)=0\), put \(\defin{C(U,W)}\coloneqq\det A(U,W)\).
We call \((s,t)\) \defin{positive} if \(C\) is nonzero as a polynomial.
A \defin{weight} \(\theta\) assigns an integer to each vertex.
Let \(\defin{\SI(s)_\theta}\) be the space of
polynomials on \(\Rep(s)\) on which base change acts by
\(\prod_i\det(g_i)^{\theta_i}\), using the inverse action on arguments.
Set
\[
 \defin{\sigma}\coloneqq-E(-,t),\qquad
 \defin{\tau}\coloneqq E(s,-).
\]
We use the determinantal description and reciprocity of quiver
semi-invariants, as in H.~Derksen and J.~Weyman~\cite{DW}.
Varying \(W\) spans \(\SI(s)_\sigma\) by the polynomials \(C(-,W)\).
Varying \(U\) spans \(\SI(t)_\tau\) by \(C(U,-)\). Hence
\[
 \defin{s\circ t}\coloneqq\dim\SI(s)_\sigma=\dim\SI(t)_\tau
\]
is the rank of the tensor \(C\). To see the equality of dimensions,
write \(C\) in the two monomial bases. The coefficient vectors of the
slices \(C(-,W)\) span the column space of its coefficient matrix,
since a polynomial vanishing at every \(W\) is zero. The opposite
slices span the row space. Thus when \(s\circ t=k\) we can write
\[
                 C(U,W)=\sum_{i=1}^k f_i(U)g_i(W)
\]
with each family a basis. In particular every evaluation matrix
\((C(U_i,W_j))_{i,j}\) has rank at most \(k\), regardless of the
size of the quiver.

\subsection{Where the quiver comes from}
Suppose \(c^\nu_{\lambda,\mu}>0\) and \(\nu\) is nonempty.
Put \(r=\ell(\nu)\), \(w=\nu_1\) and take three chains, each with \(w\)
vertices, directed towards an additional common vertex.
The entries of \(s\), read from the leaves towards the center, are
\[
 (\lambda'_w,\dotsc,\lambda'_1),\qquad
 (\mu'_w,\dotsc,\mu'_1),\qquad
 (r-\nu'_1,\dotsc,r-\nu'_w).
\]
Put \(s_o=r\) at the center. Give \(t\) the entries \(0,1,\dotsc,w-1\)
on each chain and \(t_o=w\). Then \(\sigma\) equals one on the chains
and \(-w\) at the center. The size identity
\(|\lambda|+|\mu|=|\nu|\) gives \(E(s,t)=0\).
The three-arm calculation yields
\begin{equation}\label{eq:rays}
 s\circ(Nt)=c^{N\nu}_{N\lambda,N\mu},\qquad
 (Ms)\circ t=c^{M\nu'}_{M\lambda',M\mu'} .
\end{equation}
In fact each unit of weight at a vertex of dimension \(a\) contributes
a column of height \(a\). The third partition is complemented in the
central rectangle. Multiplying the weights by \(N\) repeats the columns,
whereas multiplying the dimensions by \(M\) repeats the rows.
Conjugation of all three partitions gives the second equality.
\source{\lean{\lrdir/Skeleton/ReciprocalMonotoneProof.lean}{51}{initialThreeArmRay}
and \lean{\lrdir/Skeleton/ThreeArmPositiveLR.lean}{72}{allPositivePairsHaveLRRealizations_threeArm}.}

In Example~\ref{ex:three}, the entries on every arm are \(0,1,2\)
for both vectors, and both central entries are three. The two
rays agree. The common Euler square is
\(3^2+3(1^2+2^2)-3(1\cdot2+2\cdot3)=0\).

\subsection{The reductions used in the induction}
We use stability in the sense of A.~D.~King~\cite{King}, with
the following choice of sign. The weight of a representation of
dimension vector \(v\) is \(\theta(v)=\sum_i\theta_i v_i\).
A representation of weight zero for \(\theta\) is
\defin{semistable} if every subrepresentation has weight at most zero.
For \defin{stability} we require strict inequality for proper nonzero
subrepresentations. We consider positive pairs for which the general
source and target are stable for \(\sigma\) and \(\tau\), respectively.
When both Euler squares are negative we call the pair
\defin{stable negative}. Write
\[
 \defin{d_s}\coloneqq1-E(s,s),\qquad
 \defin{d_t}\coloneqq1-E(t,t).
\]
The two stable quotients parametrize stable representations up to
change of bases. They have dimensions \(d_s\) and \(d_t\), respectively.
For instance, the orbit of a stable \(U\) has dimension \(\sum_i s_i^2-1\),
since its endomorphisms are scalar. Subtraction from \(\dim\Rep(s)\)
gives \(d_s\). The graded ring
\(\bigoplus_{N\geq0}\SI(s)_{N\sigma}\) has this quotient as a dense
open in its projective spectrum. Its Hilbert function at positive
levels is the first ray in~\eqref{eq:rays}. Taking a sufficiently
divisible Veronese subring gives a Hilbert polynomial of degree
\(d_s\). Since the LR polynomial agrees with this count on those
levels, it too has degree \(d_s\). The other side gives \(d_t\).
The formal proof obtains the growth comparison directly.
\source{\lean{\lrdir/Skeleton/ReciprocalTree.lean}{58}{source_lrDim_eq_eulerDegree_of_stable}.}

In particular, the degree we seek belongs to the source even
though it is the target vector that is multiplied by \(N\).
The initial three-arm pair need not be stable. We use the following
consequence of the decomposition of semi-invariant spaces.

\begin{proposition}\label{prop:tree}
Fix \(k>0\). Suppose the dimensions of the LR polytopes at smaller
positive coefficients are at most \(D\), and \(d_s\leq B\) on
stable negative three-arm pairs of coefficient \(k\). Then every
LR polytope at coefficient \(k\) has dimension at most
\[
                       (k-1)\max\{1,D,B\}.
\]
\end{proposition}
\begin{proof}
Put \(A=\max\{1,D,B\}\). For every positive three-arm pair \((s,t)\)
with \(j=s\circ t\leq k\) we prove
\begin{equation}\label{eq:growth}
              s\circ(Nt)=O\bigl(N^{(j-1)A}\bigr).
\end{equation}
The implied constant may depend on the pair. We induct on the sum
of the entries of \(s\) and \(t\). If \(j=1\), the multiplicity-one
theorem for the pairing gives \(s\circ(Nt)=1\) for all \(N>0\).
Suppose \(j>1\).
Positivity gives semistability on both sides at a general pair.
Indeed, when \(C(U,W)\ne0\) we have \(\Hom_Q(U,W)=\Ext^1_Q(U,W)=0\).
For a subobject \(W'\subseteq W\), the vanishing of \(\Hom_Q(U,W')\)
gives \(E(s,\dim W')\leq0\). For a subobject \(U'\subseteq U\),
restriction gives \(\Ext^1_Q(U',W)=0\), since every collection of
off-diagonal blocks on \(U'\) extends to \(U\).
Thus \(-E(\dim U',t)\leq0\).

First suppose the general target is semistable but fails to be
stable. It has a proper nonzero subrepresentation of weight zero.
There are finitely many possible dimension vectors, and existence
for each vector is a closed condition by projectivity of the
Grassmannians. Thus some decomposition \(t=t_1+t_2\) with both
parts nonzero satisfies
\[
                 E(s,t_1)=E(s,t_2)=0,\qquad \ext(t_1,t_2)=0 .
\]
Here we used the generic subrepresentation criterion of~\cite{Lean},
which identifies occurrence of a subobject of dimension \(t_1\) in
a general target with vanishing of this generic extension dimension.
The vanishing persists for \(Nt_1,Nt_2\), as one sees by taking
direct sums of a pair with vanishing extension space.

Consequently every target of dimension \(Nt\) has a subobject of
dimension \(Nt_1\). In adapted bases the matrix in~\eqref{eq:diff}
is block triangular with square diagonal blocks. Its determinant
factors. By determinantal spanning the complete space on the source
is the span of products of the two smaller spaces. The converse
inclusion follows by adding characters. Write \(j_i=s\circ t_i\).
We obtain two inequalities,
\begin{align}
 s\circ(Nt)&\leq \bigl(s\circ(Nt_1)\bigr)\bigl(s\circ(Nt_2)\bigr),
       \label{eq:product}\\
 (j_1-1)+(j_2-1)&\leq j-1 .\label{eq:additive}
\end{align}
Indeed, products of basis elements span, giving~\eqref{eq:product}.
In particular \(j_1,j_2>0\). At \(N=1\), choose bases with strictly
increasing leading monomials \(u_1,\ldots,u_{j_1}\) and
\(v_1,\ldots,v_{j_2}\). The products with leading monomials
\[
  u_1v_1<\dotsb<u_{j_1}v_1<u_{j_1}v_2<\dotsb<u_{j_1}v_{j_2}
\]
are independent, giving~\eqref{eq:additive}. In particular \(j_i\leq j\).
Both smaller pairs have lower induction parameter. Their growth
exponents add in~\eqref{eq:product}, and~\eqref{eq:additive} bounds
the sum by \((j-1)A\). A split of the source gives the same inequalities
by reciprocity, now factoring the determinants on \(\Rep(Nt)\).

It remains to consider pairs stable on both sides. If \(E(s,s)\geq0\),
the source quotient has dimension at most one, so the growth exponent
is at most one. If \(E(t,t)\geq0\), two independently general stable
targets have no nonzero morphisms between them. Indeed, such a morphism
would be an isomorphism, whereas the evaluations of the \(j>1\)
independent sections vary projectively. The Euler formula then gives
\(\ext(t,t)=0\). Repeating the product argument shows
that the level-\(N\) space is spanned by monomials in \(j\) sections.
Its dimension is at most \(\binom{N+j-1}{j-1}\).
Finally, for a stable negative pair, the LR realization bounds the
exponent by \(D\) if \(j<k\), and the hypothesis bounds it by \(B\)
if \(j=k\). This proves~\eqref{eq:growth}. Apply it to the first ray
of~\eqref{eq:rays} and compare with the growth in
Section~\ref{sec:compression}. The empty triple has dimension zero.
\end{proof}
\source{\lean{AFPublic/Shared/RepresentationTheory/Quiver/Reduction/GenericSplit.lean}{188}{circ_add_split_bounds},
\lean{\lrdir/Skeleton/ReciprocalTree.lean}{168}{threeArm_rayGrowthUpperBound_of_terminal_bounds},
\lean{\lrdir/Skeleton/ReciprocalTree.lean}{367}{reciprocalReduction_of_horizontalDictionaries}
and \lean{\lrdir/Skeleton/ReciprocalReduction.lean}{130}{exists_lrDim_bound_of_terminal_bounds}.}

\subsection{The estimate needed after reduction}
The remaining task in Proposition~\ref{prop:tree} is to bound
\(d_s\) when both Euler squares are negative. We will first remove
common factors from the two systems of semi-invariants. In the
resulting problem we can use both degrees.
A pair is \defin{reduced} if it is stable negative, each dimension vector
has positive entries with gcd one, and on each side the complete weight
space at level one has constant gcd and every nonzero member is squarefree.
On the quivers under consideration every positive pair has a realization
of its two rays by an LR triple and its conjugate, as in~\eqref{eq:rays}.
We call this the \defin{LR realization property} of the quiver.

We also need the following condition on the two semistable opens.
On the target there is an integral weight \(\theta\), zero on \(t\)
and nonzero on each proper nonzero subdimension, with
\[
 \tau(v)<0\ \Longrightarrow\ \theta(v)<0,\qquad
 \theta(v)\leq0\ \Longrightarrow\ \tau(v)\leq0
 \qquad(0\leq v\leq t).
\]
The \(\theta\)-semistable open is nonempty and its complement has
codimension at least two. We require the corresponding property on
the other side after dualizing and reversing the arrows. We refer to
these as the \defin{two open conditions}.

\begin{proposition}\label{prop:min}
Let \(k\geq4\). On reduced pairs of coefficient \(k\) with the LR
realization property and the two open conditions,
\(\min(d_s,d_t)\) is bounded in terms of \(k\).
\end{proposition}

We prove Proposition~\ref{prop:min} in Sections~\ref{sec:flags}--\ref{sec:trace}.
The next section explains why this minimum suffices. For example,
if we want to bound the larger degree in Example~\ref{ex:five},
an estimate for the smaller one gives information about the counts
for content \((3,2)\). We need to use those counts to control the
degree for content \((2,2,1)\).

\section{Recovering the source degree}\label{sec:transfer}

\subsection{A uniform level}
Suppose the bound in Proposition~\ref{prop:min} falls on \(d_t\).
The reciprocal counts \(H(j)=(js)\circ t\) then belong to a finite
list by Proposition~\ref{prop:compression}. We will bound \(d_s\)
by one of these counts evaluated at a controlled index. This requires
a uniform way to recognize semistability.

For a representation space and a weight \(\theta\), let
\(R_j=\SI(s)_{j\theta}\). We call its elements \defin{sections}
of level \(j\). The union of the nonvanishing loci of
all \(R_j\), \(j>0\), is the semistable open. A \defin{covering level}
is an integer \(m>0\) for which \(R_m\) alone gives that open.
Finite generation gives such a level for each fixed problem. Here
both the quiver and the dimension vectors can vary.

\begin{lemma}\label{lem:cover}
On a three-arm quiver of positive width take \(s,t\) with
\(E(s,t)=0\). On either side, suppose the dimensions of the
Euler weight spaces at positive levels agree with the stretching
function of an LR triple of positive coefficient and dimension
at most \(D\). Then \(m=B_D!\) is a covering level on that side.
\end{lemma}
\begin{proof}
We use the leading-term description in~\cite{Lean}.
On a common matrix slice, the leading monomials at level \(j\)
are indexed by the integral patterns of the corresponding triple
at scale \(j\). Their exponents add under addition of patterns.
The slice uses rectangular identity matrices along the arms and two
variable matrices at the center, with the third frame fixed in reverse
order. The triangular changes of basis force the ballot inequalities
on the leading exponents. Restriction is injective, and the dimension
equals the number of patterns, so every allowed exponent occurs.

The triple obtained from the slice has the prescribed counts. Its
dimension is determined by their growth. Thus Lemma~\ref{lem:subtract}
applies with the same \(m\). Every leading monomial in degree
\(j>2m\) is the leading monomial of a product from \(R_m R_{j-m}\).
Successive cancellation in the finite-dimensional space \(R_j\) gives
\(R_j=\Span(R_m R_{j-m})\). If some section is nonzero at a point,
a sufficiently high power belongs to a degree in this range. At least
one factor in \(R_m\) must then be nonzero there.
\end{proof}
\source{\lean{\lrdir/Skeleton/ThreeArmLifts.lean}{45}{ThreeArmShapeCertificate.leadingLifts},
\lean{\lrdir/Skeleton/LeadingCover.lean}{85}{LeadingLifts.product_span} and
\lean{\lrdir/Skeleton/ThreeArmProfileCovers.lean}{38}{threeArm_profileCovers_of_dim_le}.}

The quantifier over \emph{every} such space is essential. Passing to
a perpendicular category changes the quiver. For a character on the
new quiver the extension-matrix substitution identifies its graded
pieces with the corresponding pieces on the old quiver and pulls
back nonvanishing tests. Thus the assertion that level \(m\) works
for a given class of Hilbert functions descends. We can choose the
function of interest \emph{after} the projections.

\subsection{Testing extensions by traces}

\begin{lemma}\label{lem:transfer}
Let \((s,t)\) be stable negative on a quiver with the LR realization
property. Suppose both vectors have full support and both spaces at
level one have constant gcd. For fixed \(k=s\circ t>0\), a bound
on \(d_t\) and a covering level \(m\) for \(\tau\) on the target
give a bound on \(d_s\).
\end{lemma}
\begin{proof}
Put \(H(j)=(js)\circ t\), \(r=H(m)\) and \(l=2r+2\).
We explain the trace estimate of~\cite{Lean},
\begin{equation}\label{eq:tracebound}
             m^2(d_s-1)\leq H(lm).
\end{equation}
Take independent generic sources \(U_1,U_2\) of dimension \(ms\)
and work over the field of their entries. In the target variables
put \(A_i=A(U_i,W)\). For an arrow cochain \(\xi\) from \(U_1\)
to \(U_2\), let \(J_\xi\) be the off-diagonal block in~\eqref{eq:diff}
for the corresponding extension. The matrix of interest is
\[
        B_\xi=\adj(A_1)J_\xi\adj(A_2).
\]
We use two auxiliary results of the formal proof.
\begin{enumerate}
\item Modulo the two determinant equations on the semistable open,
\(B_\xi\) is nonzero whenever \(\xi\) is not a boundary. The ideal
obtained by taking the closure of this intersection is radical.
\item Polynomial matrices \(G\) for which \(\tr(B_\xi G)\) has
weight \(lm\tau\) for every \(\xi\) span all opposite matrix blocks
at the generic point of each component.
\end{enumerate}
For the first fact, a splitting of the extension on every determinant
chart would give a polynomial splitting by the two-equation calculation
on the unstable locus. We describe that calculation in
Section~\ref{sec:scalar}. For the second, it suffices to obtain
all matrix values at one stable target. Indeed, each minimal component
of the intersection used here dominates the target space. Thus a minor
witnessing spanning at one target is still nonzero at its generic point.
Choose a stable target with independent entries that avoids the
countably many possible factors spanning one-dimensional character
spaces. The gcd hypothesis on the source permits this choice, and
the determinant in the source variables is squarefree.
Its irreducible components each have a character space of dimension at
least two. Multiplication of spaces of polynomials of dimensions \(a,b\)
has image span of dimension at least \(a+b-1\), by ordering their
leading monomials. Thus there are at most \(r-1\) components.
The adjugate at a general point of each component has rank one.
Here a twist of one means that we allow an additional factor of
the determinant character in the transformation law for a matrix.
The nonzero section provided by the covering level lets us increase
the twist without losing any values at the chosen target.

Start with a nonzero vector and take the spaces obtained by applying
matrix values of increasing twist. If a proper space so obtained
is preserved by the vertex projections, arrows and singular adjugate
blocks, the corresponding entries of the inverse matrix from that
space to its quotient have no poles. Indeed their numerators vanish
on every determinant component, and the denominator is squarefree.
The calculation in~\cite{Lean} scales across a cut in the acyclic
ordering and varies one arrow to show that these polynomial entries
vanish. Stability then excludes the proper space. Each enlargement
by an adjugate accounts for the images of a whole new component,
since the map has rank one on a dense open there. After at most
\(r-1\) steps we can reach every vector. Acting on both sides of
one rank-one map gives all matrix units at twist at most
\(2(r-1)+1\). Increase to \(2r\). The two adjugates in \(B_\xi\)
cost the two additional twists.

At a minimal prime where \(B_\xi\) can be nonzero, both adjugates
have rank one. Thus all the \(B_\xi\) there lie on a single matrix
line. Choose one \(G\) whose trace pairing on each of the finitely
many nonzero lines is nonzero. This is possible over the infinite
coefficient field by the second fact. By the first fact the kernel
of \(\xi\mapsto\tr(B_\xi G)\) lies in the space of boundaries.
The dimension of the quotient by boundaries is therefore at most
\(H(lm)\). The Euler formula gives the lower bound
\(-E(ms,ms)=m^2(d_s-1)\) on that dimension.

It remains to make the estimate uniform. By the LR realization
property and Proposition~\ref{prop:compression}, fixing \(k\)
and an upper bound on \(d_t\) leaves only finitely many functions
\(H\). For each we need just one number,
\[
                     H\bigl((2H(m)+2)m\bigr).
\]
Choose a common upper bound \(E\) for these numbers. Then
\eqref{eq:tracebound} gives \(d_s\leq 1+E/m^2\).
\end{proof}
\source{\lean{\lrdir/Skeleton/ReducibleDetector.lean}{58}{exists_oppositeTrace_detector},
\lean{\lrdir/Skeleton/ReducibleDetector.lean}{214}{source_degree_le_of_gcdOne_trace_span},
\lean{\lrdir/Skeleton/GcdOnePoles.lean}{78}{source_degree_le_of_bilateral_gcdOne}
and \lean{\lrdir/Skeleton/GcdOnePoles.lean}{93}{source_bound_of_bilateral_gcdOne}.}

\subsection{The order of the reductions}
Fix \(k>0\) and assume the smaller positive coefficients have
dimension at most \(D\). Suppose we have a bound \(C\) on the smaller
degree for the reduced pairs with the LR realization property and
the two open conditions. For \(k\geq4\) we take \(C\) from
Proposition~\ref{prop:min}. We give the short argument for \(k\leq3\)
in Section~\ref{sec:finish}.

We use two reduction results of~\cite{Lean}.
\begin{enumerate}
\item Above a threshold depending on \(k,D\), a stable negative
three-arm pair of coefficient \(k\) with large \(d_s\) gives a stable
negative pair of the same coefficient with full support and both gcds
one. Neither degree decreases. The LR realization property and the
covering statements of Lemma~\ref{lem:cover} descend to its quiver.
\item If both degrees of the resulting pair are above a threshold
depending on \(k,D\), further reduction gives a reduced pair with
the two open conditions and the LR realization property, again
with the same coefficient and neither degree smaller.
\end{enumerate}
\source{\lean{\lrdir/Skeleton/ProfileReduction.lean}{122}{exists_bilateral_gcdOne_with_profiles},
\lean{\lrdir/Skeleton/FreshAlgebraicModelReduction.lean}{37}{finishFreshAlgebraicReduction} and
\lean{\lrdir/Skeleton/ProfileTerminal.lean}{97}{terminalBound_of_reduced_min}.}

The operations are deletion of common zeros, reversal with duality
and projection away from a boundary divisor. A fixed factor in a
complete system gives such a divisor. The smaller-coefficient
hypothesis controls imprimitive vectors. For example, dividing a
nonprimitive target leaves the stability test on the source unchanged
and decreases the coefficient in the relevant case. The projections
use fewer vertices. In the second step one can also remove divisorial
boundaries for the perturbed characters.

Take \(T\) at least as large as \(C\) and both thresholds.
If we start with \(d_s>T\), the first step gives a pair with
\(d_t\leq T\). Otherwise the second step would give a reduced pair
with both degrees greater than \(C\). By Lemma~\ref{lem:cover}
the single level \(B_T!\)
covers every possible target profile at this stage.
Lemma~\ref{lem:transfer} now bounds the source degree of the first
output and hence the original source degree. We need the minimum
estimate after projection because the reciprocal degree can increase
under projection.
\source{\lean{\lrdir/Skeleton/ProfileTerminal.lean}{60}{source_bound_of_profile_descent}.}

\section{Two flags from an ordered pair of solutions}\label{sec:flags}

We turn to the estimate for the smaller degree. We will count
subrepresentations of a general representation \(V\) of dimension
\(s+t\). Three facts matter. There are at most \(k\) solutions,
they can be permuted arbitrarily by varying \(V\), and two distinct
solutions give a pair of flags. We begin with a case where one can
see the first two facts by solving a quadratic equation.

\begin{example}\label{ex:eigenlines}
Take two vertices with two arrows from the first to the second,
and put \(s=t=(1,1)\). A representation of either dimension is a
pair of scalars. In the notation of~\eqref{eq:diff} we have
\[
 A(U,W)=\begin{pmatrix} W_1&-U_1\\ W_2&-U_2\end{pmatrix},
 \qquad C(U,W)=U_1W_2-U_2W_1 .
\]
This polynomial has tensor rank two. Now give \(V\) the two arrows
\[
                   I_2,\qquad
                   T_z=\begin{pmatrix}0&1\\z&0\end{pmatrix}.
\]
A subrepresentation of dimension \((1,1)\) consists of a line at
each vertex. The identity forces the lines to agree. The second
arrow then requires their common line to be an eigenline of \(T_z\).
Since \(T_z(1,x)^{\mathsf T}=(x,z)^{\mathsf T}\), the solutions
are parametrized by \(x^2=z\). At \(z\ne0\) the solution with
parameter \(x\) has subobject \(U_x=(1,x)\) and quotient
\(W_x=(1,-x)\). We obtain
\[
  \begin{pmatrix}
  C(U_x,W_x)&C(U_x,W_{-x})\\
  C(U_{-x},W_x)&C(U_{-x},W_{-x})
  \end{pmatrix}
  =\begin{pmatrix}-2x&0\\0&2x\end{pmatrix}.
\]
The two solutions merge at zero. A loop around zero interchanges
them, or equivalently the automorphism \(x\mapsto-x\) fixes \(z\).
The diagonal entries vanish to order one in \(x\), while \(z\)
vanishes to order two. These are the orders we will meet again
in the general calculation.
\end{example}

\subsection{The rank on the determinant divisor}\label{sec:chart-rank}
In the example the Euler squares are zero and the two distinct
lines have trivial intersection. We now fix a pair as in
Proposition~\ref{prop:min}. It suffices to treat the case
where both degrees exceed \(1+\binom{k-1}{2}\).
The joint determinant is irreducible.
Moreover, after possibly passing to the opposite quiver and interchanging
the roles of the two vectors, the general point of \(C(U,W)=0\) has
a morphism of rank vector \(b\) with
\[
 s=a+b,\qquad t=b+c,\qquad a,b,c\neq0.
\]
We have \(\ext(a,b)=\ext(b,c)=0\), the pair \((a,c)\) is positive and
\begin{equation}\label{eq:small}
 \ghom(a,b),\ \ghom(b,c)\leq (k-1)^2 .
\end{equation}
These are the determinant and rank results of~\cite{Lean}.
\source{\lean{\lrdir/Skeleton/ReducedIrreducible.lean}{22}{detIrreducible_of_reduced},
\lean{\lrdir/Skeleton/GraphVelocities.lean}{191}{interior_of_choose_two_lt} and
\lean{\lrdir/Skeleton/InteriorLoss.lean}{93}{exists_interiorRank};
the bounds~\eqref{eq:small} are
\lean{\lrdir/Skeleton/InteriorLoss.lean}{107}{InteriorRank.hom_le}.
The final argument does not use them.}

Why is the determinant irreducible? A factorization decomposes
its characters into smaller tests.
In the formal proof, reducibility forces a cut among the tests across
which a nonzero extension splits on every semistable chart.
One adds complementary direct summands to the two tests, choosing
them successively so that the completed determinants are coprime.
This is possible since the systems have no fixed divisors.
An extension extended by zero is still nonzero, since a boundary
would restrict to a boundary in its original block. The splitting
contradicts the same chart calculation used in Lemma~\ref{lem:transfer}.

We explain the binomial coefficient. Put \(h=k-1\).
Suppose that neither orientation gives the required rank at a
general point of the divisor. Since both degrees exceed
\(1+\binom h2\geq h\), the rank calculation in~\cite{Lean} gives
an injective map in one orientation. Write the target as an extension
of the quotient by the source. Fix the two diagonal blocks at their
generic values and write \(Y\) for the upper right blocks.

Expand the determinant in dual bases of the two spaces of
semi-invariants. Evaluating at the source and its extension gives
\[
                       \sum_{i=0}^h x_i w_i(Y)=0 ,
\]
since the inclusion lies in the kernel of the matrix defining
the determinant. Here \(x_i\) is the value of the
\(i\)th source section and \(w_i\) that of the corresponding
target section. The \(w_i\) have constant gcd.
Order the bases so that \(w_0\ne0\).

We use two facts about this extension chart proved in~\cite{Lean}.
First, pulling back the extension along maps from the source \(U\)
to the quotient \(V\) gives the connecting map
\(\Hom_Q(U,V)\to\Ext^1_Q(U,U)\). Its \(d_s\) by \(d_s-1\)
matrix has entries linear in \(Y\). The maximal minors span the
same nonzero space as the first derivatives of the determinant
in the source variables. Differentiating the expansion in its
first argument thus puts a nonzero minor of degree \(d_s-1\)
in the span of the \(w_i\) over the field of diagonal coefficients.
Second, by moving the subrepresentation inside the fixed target
and changing its bases we obtain derivations of the rational
function field of the chart. They fix \(Y\) and every \(w_i\),
and send diagonal coefficients to polynomials of degree at most
one in \(Y\). The elements \(x_1,\dotsc,x_h\) are independent
over the common constants of these derivations.
\source{\lean{\lrdir/Skeleton/DerivativeObstruction.lean}{76}{interiorMixedComponent_or_derivativeObstruction},
\lean{\lrdir/Skeleton/DerivativeGcd.lean}{150}{exists_target_connecting_presentation},
\lean{\lrdir/Skeleton/GraphVelocities.lean}{154}{chartFiberCoordinates_of_no_interior}
and \lean{\lrdir/Skeleton/ChartFiberCoordinates.lean}{55}{ChartFiberCoordinates.separatesOnFiber}.}

We will use the following observation again in Section~\ref{sec:trace}.
If a proper subspace of rows is stable under entrywise differentiation,
its annihilator contains a nonzero row over the common constants.
Indeed, the product rule shows that the annihilator is itself stable.
Choose a nonzero row of least support in it and divide by a nonzero
entry. Each derivative vanishes at this entry and has no new
nonzero entries, so minimality forces the derivative to vanish.
\source{\lean{\rtdir/Derivation/ConstantRelation.lean}{75}{exists_constant_annihilator}.}

Starting with \(x=(x_1,\dotsc,x_h)\), we can choose \(h\) independent
rows by successively differentiating. Row \(j\), counting from zero,
requires at most \(j\) derivatives. Indeed, suppose that we have
chosen \(j<h\) rows and every derivative of \(x\) of order at most
\(j\), including \(x\) itself, belongs to their span. This span
contains the first derivatives of every chosen row. By the product
rule it is stable, so the observation gives a constant relation
among the entries of \(x\), a contradiction.

Apply the same operators to the full relation, including the term
with \(w_0\). Since every derivation fixes the \(w_i\), we obtain
an \(h\) by \(h+1\) matrix with \(w=(w_0,\dotsc,w_h)^{\mathsf T}\)
in its kernel. Deleting the first column gives the invertible matrix
just constructed. The signed maximal minors therefore form a
nonzero multiple of \(w\). The multiplier is polynomial since
the entries of \(w\) have constant gcd. Each differentiation raises
the degree in \(Y\) by at most one. Row \(j\) therefore has degree
at most \(j\), so every maximal minor has degree at most
\[
                      0+1+\dotsb+(h-1)=\binom h2 .
\]
This bounds the degrees of the \(w_i\) and hence \(d_s-1\),
contrary to our assumption.
\source{\lean{\rtdir/Derivation/ConstantWronskian.lean}{31}{exists_det_iterated_ne_zero_of_order_le},
\lean{AFPublic/Shared/LinearAlgebra/Matrix/PrimitiveKernelDegree.lean}{46}{totalDegree_le_of_primitive_kernel_rows},
\lean{\rtdir/MvPolynomial/FiberDegree.lean}{88}{FiberIndependent.totalDegree_le_choose_two}
and \lean{\lrdir/Skeleton/FiberJets.lean}{112}{sourceDegree_le_choose_two_of_separatesOnFiber}.}

For instance, take \(k=4\). We can choose the three rows in the form
\[
 \begin{pmatrix}
    x_0 & x_1 & x_2 & x_3\\
    D x_0 & D x_1 & D x_2 & D x_3\\
    P x_0 & P x_1 & P x_2 & P x_3
 \end{pmatrix},
\]
where \(D\) is one of the derivations and \(P\) is a derivation
or a composition of two. Each term in a maximal minor uses one
entry from each row, so its degree is at most \(0+1+2=3\).
Thus the injective case gives \(d_s\leq4\). If both degrees are
at least five, we have the required kernel, image and cokernel.

We return to the rank vector \(b\). For a general source \(U\)
of dimension \(s\) and a general target \(W\) of dimension \(t\),
consider the quiver Grassmannians
\[
 \defin{G}\coloneqq\Gr_a(U),\qquad \defin{H}\coloneqq\Gr_b(W).
\]
Here \(\Gr_a(U)\) parametrizes collections of subspaces of dimensions
\(a_i\) preserved by all arrows of \(U\).
A tangent vector to a subrepresentation \(L\subset U\) is a morphism
\(L\to U/L\), as follows by differentiating its graph.
Thus~\eqref{eq:small} bounds the dimensions of the two general flag
charts. It does not bound the number of independent regular one-forms
over the constant field. Even a curve can have arbitrarily many.

\subsection{The solutions and the marked one}
Take a general representation \(V\) of dimension \(s+t\).
A \defin{solution} is a subrepresentation of dimension \(s\).
The expected dimension of this problem is zero. Indeed, the product
of vertex Grassmannians has dimension \(\sum_i s_it_i\) and the
arrows impose \(\sum_{\gamma:i\to j}s_it_j\) equations. The incidence
variety over that product is a vector bundle, and the differential
of the projection to the ambient representation is invertible when
\(C(U,W)\ne0\). Positivity therefore makes the projection dominant
and generically finite.
The enumerative interpretation of the circle pairing is due to
H.~Derksen, A.~Schofield and J.~Weyman~\cite{DSW}.
We need only the following upper bound. On a graph chart, write
\(U_i,W_i\) for the subobject and quotient at solution \(i\).
For \(i\ne j\) the composite \(U_i\to V\to W_j\) is nonzero.
For \(i=j\), the tangent calculation and generic separability give
\(C(U_i,W_i)\ne0\). The evaluation matrix
\((C(U_i,W_j))_{i,j}\) is diagonal of full rank and factors
through a space of dimension \(k\). Hence there are at most \(k\) solutions.

Mark one solution \(U_0\) and put \(W_0=V/U_0\).
The other solutions will be called its \defin{partners}.
Each partner gives a single map and hence two flags. Indeed,
restrict the quotient map \(V\to W_0\) to \(U_i\). Its kernel
is contained in the marked solution and its image in the marked
quotient. The resulting exact sequence is
\[
 0\longrightarrow
 \underbrace{U_0\cap U_i}_{\subseteq U_0}
 \longrightarrow U_i\longrightarrow
 \underbrace{(U_i+U_0)/U_0}_{\subseteq W_0}\longrightarrow0 .
\]
Holding \(U_0,W_0\) fixed, we can ask how the two subspaces vary
as we vary the extension between them.
Figure~\ref{fig:flags} records why the same vector \(b\) occurs twice.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=0.76cm]
\node (A) at (0,0) {\(U_0\cap U_i\)};
\node (B) at (-1.6,1.35) {\(U_0\)};
\node (C) at (1.6,1.35) {\(U_i\)};
\node (D) at (0,2.7) {\(U_0+U_i\)};
\node (E) at (0,4) {\(V\)};
\draw (A)-- node[above left]{\(b\)} (B)-- node[above left]{\(b\)} (D);
\draw (A)-- node[above right]{\(b\)} (C)-- node[above right]{\(b\)} (D);
\draw (D)--node[right]{\(c\)} (E);
\node at (0,-.55) {\(a\)};
\end{tikzpicture}
\caption{The bottom space has dimension vector \(a\).
An edge gives the dimension vector of the corresponding quotient.
The left chain gives a flag of \(U_0\) and a flag of \(V/U_0\).}
\label{fig:flags}
\end{figure}

\subsection{Permuting the partners}
To keep track of the solutions, let the entries of the ambient arrows
be indeterminates. In Example~\ref{ex:eigenlines} we needed to adjoin
\(x\) to \(\setC(z)\) to write the two solutions. In general we adjoin
the coordinates of every solution. A permutation in the argument
below is an automorphism of this field over the ambient entries.
Take the normal closure \(K\) of the graph field over the ambient
field and let \(K_0\) be the relative algebraic closure in \(K\) of
the field generated over \(\setC\) by the entries of \(U_0,W_0\).
We take relative differentials over \(K_0\).
\begin{enumerate}
\item There are \(n\) partners with \(1\leq n\leq k-1\).
Every permutation of the partners is induced by an automorphism
fixing the marked graph field and \(K_0\).
\item The two flags have dimensions \(a,b\) and are jointly general
in their flag charts. Their parameters, with the outputs \(U_0,W_0\)
held fixed, give independent sets of tangent directions.
\item The field fixed by the partner permutations is rational over
\(K_0\), with parameters from the marked graph and the upper arrow blocks.
\end{enumerate}
\source{\lean{\lrdir/Skeleton/SymmetricMonodromy.lean}{91}{reduced_symmetric_monodromy},
\lean{\lrdir/Skeleton/GeometricPartners.lean}{100}{geometric_partner_permutations},
\lean{\lrdir/Skeleton/GenericCross.lean}{100}{generic_cross},
\lean{\lrdir/Skeleton/CrossRank.lean}{43}{graph_difference_rank},
\lean{\lrdir/Skeleton/OrderedGeneric.lean}{104}{exists_ordered_generic}
and \lean{\lrdir/Skeleton/PartnerTrace.lean}{35}{rationalQuotient_of_fixed}.}

We outline the ramification calculation behind the first two facts.
In a basis adapted to a graph the arrows have blocks
\(\left(\begin{smallmatrix}U&X\\0&W\end{smallmatrix}\right)\).
Differentiating the change of graph produces \(A(U,W)\) in the
lower left block. All other blocks give identity maps after elimination.
Thus the Jacobian of the map forgetting the solution is, up to sign,
\(C(U,W)\). For a second graph with difference \(D\), the graph equation
is \(D(U+XD)=WD\), with vertex indices understood.
In bases adapted to \(\ker D\) and \(\operatorname{im}D\), the two
graphs have separate extension variables. At the generic critical
point of the first graph the second graph is unramified. The proof
uses primitivity of the critical equation in one of these sets of
variables.

Write \(\pi\) for the map forgetting the solution, \(d=C(U,W)\)
for its critical equation and \(g\) for the equation of the branch
image. The uniqueness of the critical graph gives a birational map
of the critical divisor onto its image in characteristic zero.
At a general critical point the differential along the divisor
therefore surjects onto the tangent space of \(g=0\). The full
differential is singular, so its image is that same tangent space.
Thus \(g\circ\pi\) vanishes to order at least two along \(d=0\).
An order \(e\) contributes at least \(e-1\) to the order of the
Jacobian by the chain rule. Since the Jacobian has order one,
we get \(e=2\).

We must also account for the other graphs when two solutions
coalesce. The integrality argument in~\cite{Lean} shows that all
conjugate graphs stay in the chart at this valuation. It uses a
change of splitting taking a difference entry \(z\) to \(z/(1+tz)\).
A pole would give residue \(1/t\) for every nonzero scalar \(t\),
contradicting a fixed polynomial relation after undoing the change
of splitting. Now the two branches at the critical graph are
interchanged by inertia, while every other graph is unramified
and fixed. This gives a single transposition.
\source{\lean{\lrdir/Skeleton/CriticalBranch.lean}{138}{critical_divisor_double},
\lean{\lrdir/Skeleton/IntegralGraphs.lean}{60}{integral_of_chart}
and \lean{\lrdir/Skeleton/BranchSwap.lean}{195}{inertia_branch_swap}.}

To obtain all transpositions one must also exclude
a system of blocks. In the formal argument every nontrivial intermediate
field of the marked graph field over the ambient field contains a
function with a simple pole at the critical prime. To see this,
intersect the intermediate field with the chart polynomial ring.
Implicit differentiation with respect to the ambient entries introduces
at most a single Jacobian denominator. In the absence of such a pole,
the intersection is stable under these derivatives. Give weight one
to the arrow entries and zero to the graph coordinates. The Euler
operator preserves the intersection, so we can take homogeneous parts.
Each ambient derivative lowers weight by one. Weight-zero elements
therefore have all derivatives zero and are constant. In positive
weight, Euler's identity expresses the element in ambient coordinates
by induction. Multiplying any element of the intermediate field by a
suitable ambient polynomial makes it integral over the ambient ring,
hence regular on the chart. Thus the intermediate field would be the
ambient field itself.

If the graph of conjugate swaps were disconnected, its components
would form a nontrivial block system. The stabilizer of the component
containing the mark contains the point stabilizer and every conjugate
swap. Its fixed field would be strictly larger than the ambient field
and unramified at the branch divisor. Pullbacks of its elements would
have even order at the critical prime, excluding a simple pole. Hence
the graph is connected.
Transpositions along a connected graph generate the symmetric group.
For the assertion about \(K_0\), use a collision of two partners
away from the mark. The marked diagonal entries remain independent
after specialization. Thus the valuation is trivial on the field
they generate and on its relative algebraic closure. The branch swap
preserves residues, hence fixes this closure pointwise. Conjugation
gives the other partner swaps.
\source{\lean{\lrdir/Skeleton/ChartDescent.lean}{68}{exists_critical_pole}
and \lean{\lrdir/Skeleton/GeometricPartners.lean}{100}{geometric_partner_permutations}.}

Specializing two colliding solutions shows that any relation on
\((U_i,W_j)\), \(i\ne j\), vanishes at the generic point of the
determinant. Hence the only relations are multiples of \(C\).
The one-dimensional kernel of~\eqref{eq:diff} on this divisor now
gives the claimed ranks. To check independence of the two flags we count the parameters
of the ordered pair in the frame of the marked solution.
Choosing the first flag adds \(\sum_i a_i b_i\) parameters and
sets \(\sum_{\gamma:i\to j}a_i b_j\) arrow entries to zero in
adapted bases. The net increase is \(E(a,b)\). The second flag
likewise contributes \(E(b,c)\). Choosing the isomorphism between
the two copies of the middle space adds \(\sum_i b_i^2\) parameters.
The graph equation now determines the middle block of \(X\) on
each arrow, removing \(\sum_{\gamma:i\to j}b_i b_j\) parameters.
Altogether the change is
\[
           E(a,b)+E(b,c)+E(b,b)=E(s,t)-E(a,c)=0.
\]
We can recover all the original marked coordinates from this list.
Since they are algebraically independent and the lists have the same
size, the new coordinates are algebraically independent as well.
The two flag charts use disjoint sets of these coordinates, each
with its own diagonal representation. Hence the tangent directions
over the two fixed diagonal representations are independent by
separability.
\source{\lean{AFPublic/Shared/RepresentationTheory/Quiver/Schofield/OrderedParameters.lean}%
{75}{card_orderedVar} and
\lean{\lrdir/Skeleton/OrderedGeneric.lean}{33}{ordered_independent}.}

\subsection{What must be counted}
A rational one-form over a ground field will be called
\defin{regular} if it lifts to differentials over each valuation
subalgebra containing the ground field. We use \defin{closed} in
the sense of the exterior differential. For the trace argument it
suffices that a form evaluate integrally on derivations preserving
each discrete valuation ring. The stronger condition implies this
by writing the lifted form as a sum of terms \(u\,dv\).

For example, on a chart with coordinates \(z_j\), write a one-form
as \(\sum_j f_j\,dz_j\). Closedness says that
\(\partial_i f_j=\partial_j f_i\). It is this symmetry of the
derivatives that will let us count forms in Section~\ref{sec:trace}.

The two steps of the proof of Proposition~\ref{prop:min} run in
opposite directions. In Sections~\ref{sec:scalar}--\ref{sec:curves},
large degrees force many forms. In Section~\ref{sec:trace}, the
permutations of the partners limit how many such forms we can have.

More precisely, we construct \(p\) regular closed forms from the first
flag and \(q\) from the second. At one partner each family is linearly independent
over \(K_0\), and
\begin{equation}\label{eq:degrees}
           d_s\leq k-1+p,\qquad d_t\leq k-1+q .
\end{equation}
Transport to partner \(i\) gives families \(\alpha_{i,l}\) and
\(\beta_{i,h}\). Their ranks over \(K\), say \(t_1,t_2\), are at most
\(\ghom(a,b)\) and \(\ghom(b,c)\), respectively. At any one label
their joint rank is \(t_1+t_2\), by the independence of the flag
directions. The problem is to bound \(\min(p,q)\) over the smaller
field. The distinction between the two fields is essential.
On a line, for instance, \(dz,z\,dz,\ldots,z^l\,dz\) are independent
over the constants and have rank one over the rational functions.
These particular forms have poles at infinity. We will need regularity
to obtain identities relating the different labels.

Once we know \(\min(p,q)\leq R\), the estimate follows at once,
\[
                 \min(d_s,d_t)\leq k-1+\min(p,q)\leq k-1+R .
\]
For a first reading one can take~\eqref{eq:degrees} as given and
continue with Section~\ref{sec:trace}.

\section{Keeping the determinant fixed}\label{sec:scalar}
\subsection{The derivative}
Choose a stable source \(U\) with entries algebraically independent
over \(\setQ\), in the general locus where \(f=C(U,-)\) is irreducible.
Irreducibility here is a statement about a slice. In the formal proof
one uses the joint irreducibility, absence of fixed divisors and
primitivity to exclude a geometric factorization of the generic slice.
Write \(A=A(U,W)\) and \(B=\adj(A)\). The projective map
\(\Phi:U\mapsto[C(U,-)]\) has target of dimension \(k-1\).
If \(J\) denotes the variation of \(A\), Jacobi's formula gives
\[
  d\Phi\colon\Ext^1_Q(U,U)\longrightarrow
       \SI(t)_\tau/\setC f,\qquad
  [J]\longmapsto[\tr(BJ)] .
\]
Orbit directions give multiples of \(f\), so the map is well defined.
The source has dimension \(d_s\). It remains to produce at least
\(\dim\ker d\Phi\) independent forms.

Why should a deformation fixing the determinant produce a form?
The hypersurface \(f=0\) stays fixed, but at a general point its
matrix kernel is a line which can move. A column of the adjugate
gives a vector on this line. We measure the motion by comparing
the scalars needed to make this vector regular and nonzero on
different charts.

Let \(F\) be the function field of \(f=0\). Write \(R=\setC[\Rep(t)]/(f)\).
We use the local rings \(R_P\) for primes \(P\) of \(R\) of height
at most one whose generic points lie in the \(\tau\)-semistable open.
Their preimages in the ambient polynomial ring have height at most two.
Let \(S_P\subset F\) be their integral closures. Over \(F\) we have
\(B=w\ell\) for a nonzero column \(w\) and a row \(\ell\).
Choose \(c_P\in F^\times\) for which \(c_Pw\) has entries in \(S_P\)
generating the unit ideal. Such scalings exist since these normalizations
are fields or semilocal Dedekind domains.

Choose a linear lift of the tangent classes to arrow variations.
The independence of the entries of \(U\) permits us to prescribe their
derivatives and extend to an absolute derivation of \(\setC\)
by a transcendence basis. Fix the variables of \(W\). For a class in
\(\ker d\Phi\), we have \(\delta f\in\setC f\), so the derivation
descends to \(F\). This gives the linear map
\begin{equation}\label{eq:log}
 \defin{\kappa}\colon\ker d\Phi\longrightarrow
 \frac{\prod_P F}{\Delta F+\prod_P S_P},\qquad
 [J]\longmapsto\left[\left(\frac{\delta c_P}{c_P}\right)_P\right],
\end{equation}
where \(\Delta F\) denotes the constant families.

\begin{lemma}\label{lem:inject}
The map in~\eqref{eq:log} is injective.
\end{lemma}
\source{\lean{\lrdir/Skeleton/LogInjection.lean}{37}{exists_log_injection},
\lean{\lrdir/Skeleton/RowResidue.lean}{33}{residue_of_log}
and \lean{AFPublic/Shared/RepresentationTheory/Quiver/Schofield/ResidueSplitting.lean}{51}{ResidueSplitting.divisorial}.}

\subsection{The singular branches}
To prove Lemma~\ref{lem:inject} we first study the singular primes.
At such a prime write \(\mathfrak m\) for the maximal ideal of
\(R_P\). The local calculation in~\cite{Lean} shows that all entries
of \(B\) vanish there and that \(f\) has a nondegenerate quadratic
term on a transverse plane. We explain why the latter gives
\(\mathfrak m S_P\subseteq\mathfrak m\), the conductor inclusion
that will allow us to return from the normalization.

Choose generators \(a,b\) of \(\mathfrak m\) coming from parameters
of the two-dimensional regular local ring before imposing \(f=0\).
Writing the equation in the square of the parameter ideal and
changing generators so the coefficient of \(b^2\) is a unit gives
\[
                  b^2=c a^2+d ab,\qquad d^2+4c\in R_P^\times .
\]
We give a short variant of the argument in~\cite{Lean}. Put \(z=b/a\)
and \(T=R_P[z]\). Then \(z^2-dz-c=0\), so \(T\) is finite over \(R_P\)
and \(\mathfrak m T=aT\). The quotient \(T/aT\) is a quotient of
the algebra over the residue field defined by this separable quadratic.
It is therefore a product of fields. Each localization of \(T\) at
a maximal ideal has maximal ideal generated by \(a\), so it is a
discrete valuation ring. Hence \(T=S_P\). Finally
\(aT=aR_P+bR_P=\mathfrak m\), as claimed.
\source{\lean{\rtdir/MvPolynomial/LocalNode.lean}{31}{local_node_conductor}
and \lean{\lrdir/Skeleton/ColumnConductor.lean}{39}{cofactor_conductor}.}

If \(\kappa([J])=0\), we have a single \(h\in F\) with
\(\delta c_P/c_P-h\in S_P\) for every \(P\). Put \(K=w(\delta\ell-h\ell)\).
Since \(B=w\ell\ne0\) and \(AB=BA=0\), we have \(Aw=0\) and
\(\ell A=0\). Differentiating the latter gives \((\delta\ell)A=-\ell J\).
Thus \(AK=0\) and \(KA=-BJ\).
\source{\lean{AFPublic/Shared/LinearAlgebra/Matrix/RowResidue.lean}{24}{adjugate_row}
and \lean{AFPublic/Shared/LinearAlgebra/Matrix/RowResidue.lean}{41}{row_residue}.}

Put \(v=\delta w+hw\). By Section~\ref{sec:common},
\(\delta\) preserves \(S_P\). Thus every entry of
\[
 c_Pv=\delta(c_Pw)-(\delta c_P/c_P-h)c_Pw
\]
belongs to \(S_P\). Choose a row \(r\) over \(S_P\) with \(r(c_Pw)=1\). Since
\(rB=\ell/c_P\), the product rule gives
\[
                   K=\delta B-(c_Pv)rB .
\]
The entries of \(\delta B\) are polynomial. Those of \(B\) lie
in the conductor, since they vanish at singular primes and
\(S_P=R_P\) at regular primes. Hence \(K\) has entries in \(R_P\).
\source{\lean{AFPublic/Shared/LinearAlgebra/Matrix/RowResidue.lean}{65}{row_residue_mem}.}

\subsection{Removing denominators}
Write \(K=K_0/s_0\) modulo \(f\) with \(s_0\) coprime to \(f\).
For polynomial matrices \(V_1,V_2\) we have
\[
 AK_0=fV_1,\qquad s_0 BJ+K_0 A=fV_2.
\]
Multiplication by \(B\) on the first equation and by \(A\) on the
second gives \(K_0=BV_1\) and \(s_0J+V_1A=AV_2\).
The last identity splits the variation after inverting \(s_0\).
The regularity of \(K\) at the tested primes controls the possible
poles of this splitting.

The two-equation argument of~\cite{Lean} replaces the denominator by a
power of a second determinant \(d\) coprime to \(f\). For a numerator
\(V\) one must show \(\adj(A)V\in(f,d^N)\) entrywise.
At a split destabilizing point the two equations have positive weights
\(b,Nb\). The weights of the entries being tested are
\((N+1)b+e\) with \(e\in\{-1,0,1\}\).
They exceed \(b+Nb-2\). The local two-equation estimate shows that a
nonzero residue of this weight must survive on the semistable locus.
This contradicts local splitting there. Cancelling \(d^N\) gives the
polynomial splitting. The equivariant calculation on the vertex and
arrow blocks of~\eqref{eq:diff} then makes the original variation a
change of bases. This proves Lemma~\ref{lem:inject}.
\source{\lean{AFPublic/Shared/RepresentationTheory/Quiver/PairResidueSupport.lean}{177}{exists_semistable_pairSupport},
\lean{\lrdir/Skeleton/FullChart.lean}{81}{full_chart_survival}
and the column and residue splitting results of~\cite{Lean}.}

\subsection{Two ways to count the forms}\label{sec:common}
Lemma~\ref{lem:inject} says that a nonzero variation fixing the
determinant always leaves a discrepancy among the local scalings of
one column. We turn these discrepancies into a dimension bound.

\begin{proposition}\label{prop:regular}
The determinant field \(F\) carries at least \(\dim\ker d\Phi\)
regular closed one-forms independent over \(\setC\).
\end{proposition}

The proof using Hodge symmetry and the formalized proof in
Sections~\ref{sec:product}--\ref{sec:curves} share the same first step.
They rejoin in Section~\ref{sec:passage}. Put \(m=\dim\ker d\Phi>0\),
since the result is immediate for \(m=0\).
Choose a basis of this kernel and let \(\delta_1,\ldots,\delta_m\)
be the corresponding derivations of \(F\) from~\eqref{eq:log}.
Let \(B_0\subset\setC\) be the common field of constants of the
\(\delta_j\). It is algebraically closed by separability. Let \(L\)
be generated over \(B_0\) by the coordinates of \(W\) in \(F\).
Then \(F=L\setC\) and \(L,\setC\) are linearly disjoint over \(B_0\).
Indeed, in a shortest dependence of \(B_0\)-independent elements of
\(L\) over \(\setC\), normalize one coefficient to one. Differentiating
gives shorter relations, so all coefficients belong to \(B_0\).

Dividing \(f\) by a nonzero coefficient gives an equation over
\(B_0\), since each \(\delta_j f\) is a scalar multiple of \(f\).
\source{\lean{\rtdir/Derivation/ConstantModel.lean}{21}{Derivation.exists_constant_model}.}

Here is why \(\delta_j\) preserves \(S_P\) in Lemma~\ref{lem:inject}.
Automorphisms of \(\setC\) over \(B_0\) act on \(F\) fixing \(L\).
Every invariant subspace of the complex span of \(L\) is spanned by
its elements in \(L\). Indeed, intersect it with the span of any
finite subset of a \(B_0\)-basis of \(L\). Uniqueness of reduced
row echelon form forces all entries of the resulting basis matrix
to lie in the fixed field \(B_0\).

Let \(S\) be the normalization of \(R\). Its conductor in \(R\) is
nonzero by finiteness of normalization and invariant since the
automorphisms preserve \(R\). It therefore contains a nonzero
\(b\in L\). Now \(S\subseteq b^{-1}R\) lies in the complex span of
\(L\), so the same argument gives \(S=\operatorname{span}_{\setC}(S\cap L)\).
Thus each \(\delta_j\) preserves \(S\) by acting on the coefficients.
Localization gives the assertion for \(S_P\) by the quotient rule.
\source{\lean{\rtdir/NormalizationDescent.lean}{25}{normalization_descent}
and \lean{\rtdir/Branch/LocalVelocity.lean}{66}{local_coefficient_velocity}.}

\subsection{A short proof using Hodge symmetry}\label{sec:hodge}
On a smooth projective complex variety \(X\), Hodge symmetry gives
\[
             \dim H^1(X,\mathcal O_X)=\dim H^0(X,\Omega^1_X).
\]
We use the left side to count discrepancies. Concretely, on an affine
open cover \((X_i)_i\), a class on the left is represented by regular
functions \(u_{ij}\) on \(X_i\cap X_j\) with \(u_{ij}+u_{jh}=u_{ih}\)
on triple intersections. Its class vanishes precisely when
\(u_{ij}=a_i-a_j\) for regular functions \(a_i\) on \(X_i\).
This is the \v{C}ech description of \(H^1\), since the intersections
are affine.

\begin{proof}[First proof of Proposition~\ref{prop:regular}]
Take a projective closure of our hypersurface over \(B_0\), resolve it
over \(B_0\) by H.~Hironaka's theorem, and extend scalars to
\(\setC\). For the resolution see J.~Koll\'ar~\cite[Theorem~36]{Kol}.
We obtain a smooth projective variety \(X\) with function field \(F\).
The order of these operations matters. On an affine chart defined
over \(B_0\), each \(\delta_j\) differentiates only the complex
coefficients. In particular it preserves the chart ring and all
its localizations by the quotient rule.

At each prime divisor \(E\) of \(X\) record the integer
\[
                 n_E=-\min_{w_l\ne0}\operatorname{ord}_E(w_l).
\]
This is the order of the scalar needed to clear the poles of \(w\)
and leave at least one entry a unit. Only finitely many \(n_E\)
are nonzero. Since \(X\) is smooth, the divisor \(\sum_E n_E E\)
has local equations \(c_i\in F^\times\) on an affine cover.
Indeed, regular local rings are factorial~\cite[Tag 0AG0]{Stacks}.
Thus \(c_i/c_j\) is a unit on \(X_i\cap X_j\), even at points where
several entries of \(w\) vanish together.

For \(\delta\) in the span of the chosen derivations put
\[
       u_{ij}(\delta)
        =\frac{\delta(c_i/c_j)}{c_i/c_j}
        =\frac{\delta c_i}{c_i}-\frac{\delta c_j}{c_j}.
\]
These functions are regular on the overlaps and their sums telescope.
They define a linear map \(\ker d\Phi\to H^1(X,\mathcal O_X)\).
Suppose the class vanishes. Writing \(u_{ij}=a_i-a_j\) as above
gives a single \(h\in F\) with
\[
                   \frac{\delta c_i}{c_i}-h=a_i
                      \quad\text{on every }X_i .
\]

We check that the same \(h\) works at every branch tested
in~\eqref{eq:log}. Let \(V\) be a localization of \(S_P\) at a
maximal ideal. The case \(V=F\) imposes no condition. Otherwise
\(V\) is a discrete valuation ring. Properness gives a center
\(x\in X\) with \(\mathcal O_{X,x}\subseteq V\). The morphism to
the projective closure factors through its normalization since
\(X\) is normal. The chosen branch already
gives a map from \(\operatorname{Spec}V\) to the normalization.
The map through \(X\) agrees with it at the generic point, hence
everywhere by separatedness. The image of \(x\) thus has local
ring \(V\). Consequently
\[
                          V\subseteq\mathcal O_{X,x}\subseteq V .
\]
Thus \(x\) has codimension one. On a chart containing \(x\),
the two scalars \(c_i\) and \(c_P\) have the same order, by the
definition of \(n_E\). Their quotient is a unit of \(V\), so its
logarithmic derivative lies in \(V\). We conclude that
\(\delta c_P/c_P-h\in V\). Intersecting over the branches puts
this difference in \(S_P\). By Lemma~\ref{lem:inject} the tangent
class is zero.

We have proved \(m\leq\dim H^1(X,\mathcal O_X)\). Hodge symmetry
and degeneration of the Hodge to de Rham spectral sequence give
\(m\) independent global one-forms on \(X\), all closed
\cite[\S0.10, (0.10.7) and Theorem~0.10.3]{CDL}. They remain
independent over \(\setC\) on restriction to the generic point.
Every valuation ring of \(F\) containing \(\setC\) has a center
on \(X\) by properness. Pulling the forms back to this ring gives
the required regularity.
\end{proof}

\section{An obstruction on a product}\label{sec:product}

We now give the second proof of Proposition~\ref{prop:regular}.
The common correction \(h\) in~\eqref{eq:log} suggests a counting
question. If a single rational function cannot remove all the poles,
how many choices are needed so that one works near each point?
We ask this on a product of \(m\) copies of the divisor.
The independent classes force at least \(m+1\) choices. If there are
only \(d\) independent forms, Section~\ref{sec:curves} supplies
\(d+1\) choices. Comparing the two numbers gives \(m\leq d\).

Let \(A_i\subset F\) be a finite family of affine \(\setC\)-algebras
with fraction field \(F\), and take \(h_i\in F^m\) for \(m>0\).
Use \(m\) independent copies of \(F\), with maps \(e_l\) to the
fraction field of \(F^{\otimes m}\), the tensor product over \(\setC\).
For \(y=(i_1,\ldots,i_m)\) write
\[
 B_y=\bigotimes_{l=1}^m A_{i_l},\qquad
 H_y=\sum_{l=1}^m e_l(h_{i_l}).
\]
Call a list of rational vectors \(T_a\) a \defin{cover} if at every
closed point of every product chart \(B_y\), at least one of the
differences \(T_a-H_y\) has all entries regular there.

\begin{lemma}\label{lem:cube}
If the \(m\) columns of the array \((h_i)_i\) are independent in
\(\prod_i F/(\Delta F+\prod_i A_i)\) over \(\setC\), then every
cover has at least \(m+1\) members.
\end{lemma}
\begin{proof}
Suppose \(m\) members suffice, allowing repetitions. For fixed \(y\),
let \(I_a\subseteq B_y\) be the ideal of common denominators of the
entries of \(T_a-H_y\). No maximal ideal contains their sum.
Write \(1=\sum_a b_a\) with \(b_a\in I_a\). The vectors
\(H'_y=\sum_a b_a T_a\) satisfy \(H'_y-H_y\in B_y^m\).

Fix a base label \(o\) and final labels \(x_1,\dotsc,x_m\).
For each factor \(r\) choose an order \(<_r\) of \(1,\ldots,m\).
For a row-valued function \(G\) of the labels let \(D_iG\) be
its change as label \(i\) goes from \(o\) to \(x_i\). During
this change we set label \(r\ne i\) equal to \(x_r\) if
\(i<_r r\), and to \(o\) otherwise. For \(m=2\) we choose
one horizontal and one vertical edge independently.
The solid arrows give the choice \(1<_1 2\) and \(2<_2 1\).
\[
\begin{tikzpicture}[baseline=-.5ex,scale=0.85]
\node (a) at (0,-.8) {\((o,o)\)};
\node (b) at (3,-.8) {\((x_1,o)\)};
\node (c) at (3,.8) {\((x_1,x_2)\)};
\node (d) at (0,.8) {\((o,x_2)\)};
\draw[->,thick] (a)--(b);
\draw[->,thick] (a)--(d);
\draw[->,dashed] (b)--(c);
\draw[->,dashed] (d)--(c);
\end{tikzpicture}
\]
The determinant with rows \(D_iH'\) vanishes, since all differences
belong to the span of \(T_a-T_1\) for \(2\le a\le m\).

We now pair these determinants with duals of the independent classes.
For each \(i\) choose linear functionals
\(\lambda_{ia}\colon F\to\setC\) vanishing on \(A_a\) with
\[
   \sum_a\lambda_{ia}=0,\qquad
   \sum_a\lambda_{ia}(h_{aj})=\delta_{ij}.
\]
These are the components of a dual functional on the quotient in
the hypothesis. Apply \(\bigotimes_i\lambda_{i x_i}\) to
\(\det(D_iG_j)_{ij}\) and sum over all final labels and all
orders. Denote the result by \(P(G)\). We use only entries in
the tensor product. For \(G=H\) the entries of the matrix are
\(e_i(h_{x_i j}-h_{oj})\). Thus each choice of orders gives
the determinant of the identity after pairing and summing over
labels. Hence \(P(H)=(m!)^m\).

We show that \(P(H')=P(H)\). By multilinearity it suffices to
show that each term with at least one column from \(H'-H\)
vanishes. We may take the columns in such a term to be products
\[
                  G_j(y)=\prod_i e_i(u_{ji}(y_i)).
\]
For a correction column we have \(u_{ji}(a)\in A_a\). Indeed, we
expand its value on each chart into pure tensors and extend each
factor by zero at other labels. For a column from \(H\) we take
one summand, so all but one factor are identically one.

For each \(i\), start with \(\prod_j u_{ji}(o)\) and change
the arguments one at a time to \(a\) in order \(<_i\).
Apply \(\lambda_{ia}\) to the change in the product when we
switch argument \(j\). Sum over \(a\) and the orders in factor
\(i\) to obtain \(M_{ij}\).
Then
\[
                            P(G)=\det M .
\]
Indeed, in the determinant term \(\prod_i D_iG_{\pi(i)}\),
group the factors by their field of origin. In field \(i\)
we obtain the change at step \(\pi(i)\) in the order obtained
by relabeling \(j\) as \(\pi(j)\). Relabeling permutes the
orders in each field independently, giving \(\prod_i M_{i,\pi(i)}\)
after pairing and summing.

Replace one correction column of \(M\) by the sum of all columns.
If all \(u_{ji}(a)\) in factor \(i\) belong to \(A_a\) for every
\(a\), this sum is zero in row \(i\). Indeed, the changes telescope.
Regularity kills the final product and \(\sum_a\lambda_{ia}=0\)
kills the initial product. Otherwise some column from \(H\) uses
factor \(i\) alone. This column vanishes outside row \(i\), so
the cofactor of our replacement entry in that row is zero.
Expansion along the replaced column gives \(\det M=0\).
Thus \(0=P(H')=P(H)=(m!)^m\), a contradiction.
\end{proof}
\source{\lean{AFPublic/Shared/LinearAlgebra/ProductPairing.lean}{310}{CechCube.no_affine_product}
and \lean{AFPublic/Shared/LinearAlgebra/CechCubeProjection.lean}{25}{CechCube.no_local_cover}.}

\subsection{The local data for the adjugate}
Take \(m=\dim\ker d\Phi>0\) and choose derivations
\(\delta_1,\ldots,\delta_m\) representing a basis.
At each branch of every \(S_P\), choose an entry \(w_l\) for which
\(c_P w_l\) is a unit. The branch is a localization at a maximal
ideal. The local representatives on a chart with this choice are
\begin{equation}\label{eq:h}
 h_{ij}=-\delta_j(w_l)/w_l .
\end{equation}
Indeed, their differences from the corresponding entries of
\(\kappa\) are logarithmic derivatives of units, hence regular there.
We use smooth affine charts of the normalization around these branches,
shrinking them as needed in the construction below. A finite list
suffices by Noetherianity. If a combination of the columns admitted
a common correction on the charts, it would admit the same correction
at every branch, hence in each \(S_P\) by localization. This contradicts
Lemma~\ref{lem:inject}. Thus Lemma~\ref{lem:cube} applies.

\section{Fixed evaluations on auxiliary curves}\label{sec:curves}

We continue the proof of Proposition~\ref{prop:regular} by interpolation.
We may assume \(m=\dim\ker d\Phi>0\). Suppose the space of regular
closed forms has dimension \(d<m\). We will construct a cover with
\(d+1\) members, contradicting Lemma~\ref{lem:cube}. On each auxiliary
curve we fix a set of evaluation points. At every product point
some determinant of evaluations is nonzero, but the choice can
depend on the point and the curve. We will form \(d+1\) weighted
sums of products of determinants. At each product point one of
these sums will work on all the curves at once.

\subsection{Separating the moving coefficients}\label{sec:parameters}
Recall from Section~\ref{sec:common} that \(L\) is the field of
the fixed coordinates over \(B_0\), and that \(F=L\setC\).
Only finitely many complex coefficients occur in expressions for the
entries of \(w\) over \(L\). Choose a transcendence basis \(u_1,\dotsc,u_r\)
for the field they generate over \(B_0\). We need only the values
of our derivations on these parameters.

We use the following observation about fields \(\kappa\subseteq A\subseteq E\)
of characteristic zero. Every \(\kappa\)-derivation \(A\to E\) extends to
\(E\). Indeed, a transcendence basis of \(A/\kappa\) extends to one of
\(E/\kappa\). Their differentials are bases of the corresponding spaces of
differentials, by separability. Thus
\[
             E\otimes_A\Omega_{A/\kappa}\longrightarrow\Omega_{E/\kappa}
\]
is injective. We extend the linear functional given by the derivation
from the image to the whole space of differentials. Moreover, two derivations agreeing
on \(A\) agree at each element algebraic over \(A\), as we see by
differentiating its minimal polynomial.

For each \(i\), let \(B_i\) be the algebraic closure inside \(\setC\)
of the field obtained by adjoining the other parameters to \(B_0\).
The coefficients lie in a finite extension \(F_i\) of \(B_i(u_i)\)
inside \(\setC\). Choose a \(B_i\)-derivation of \(F_i\) taking
\(u_i\) to one and extend it to \(\setC\). Since \(L\) and \(\setC\)
are linearly disjoint over \(B_0\), it extends to a derivation \(Z_i\)
of \(F\) fixing \(L\). On the entries of \(w\) we get
\[
 \delta_j w=\sum_{i=1}^r\delta_j(u_i)Z_i w .
\]
Indeed, the two derivations agree on \(L\) and the \(u_i\).
The entries are algebraic over \(L(u_1,\dotsc,u_r)\).
\source{\lean{\rtdir/Derivation/FieldLift.lean}{26}{exists_field_extension},
\lean{\rtdir/Derivation/ChartDirections.lean}{64}{chart_expansion}
and \lean{\rtdir/Derivation/ParameterDirections.lean}{28}{parameter_expansion}.}

Normalize the projective line over \(B_i\) in \(F_i\) and extend
scalars to \(\setC\). We get a curve \(C_i\) with parameter \(z\)
and a marked point \(P_i\) at which \(z=u_i\). The original embedding
of the coefficient field in \(\setC\) specifies the point.
The independent copy of the coefficients on \(C_i\) gives a column
\(\widetilde w\) on the curve over \(F\) satisfying
\[
 \widetilde w(P_i)=w,\qquad
 (\partial_z\widetilde w)(P_i)=Z_i w .
\]
The parameter is unramified at the mark since the branch values
are algebraic over \(B_i\) and \(u_i\) is transcendental over \(B_i\).

On the two affine opens over the \(z\)-line and the \(z^{-1}\)-line
use the fractional ideals generated by the lifted entries.
These are invertible on the smooth curve and agree on the overlap.
We use two extension facts proved in~\cite{Lean}. The line extends
over valuation subalgebras of \(F\) containing \(\setC\).
Also, on a neighborhood of each tested branch one can choose
presentations on both opens for which the entry selected
in~\eqref{eq:h} generates at the mark. For the latter assertion the
ratios \(w_j/w_l\) are regular at the branch. Descent of normalization
to the fixed field lets one write these ratios using coefficients
that lift to the curve, with denominators still units at the mark.
There are only finitely many curves, so we take common neighborhoods.
\source{\lean{\rtdir/Derivation/MarkedDirections.lean}{19}{ParameterCurve.marked_directions},
\lean{\rtdir/Branch/SimultaneousCover.lean}{24}{simultaneous_marked_cover}
and \lean{\rtdir/Derivation/ColumnCurve.lean}{27}{column_curve_differentials}.}

\subsection{Why the line extends}
We include the argument for the first extension fact since the
valuation ring need not be Noetherian. Let \(A\) be a valuation
subalgebra of \(F\) with fraction field \(F\), and \(U\) the ring of
one affine curve chart. After clearing denominators on the generic
fiber, contract the ideal to \(I\subseteq S=A\otimes_{\setC}U\).
The quotient \(S/I\) is torsion-free over \(A\).

First \(I\) is finitely generated. Pull it back to a polynomial ring
and homogenize. In each degree the quotient is finite torsion-free
over \(A\), hence free, so the homogeneous piece of the ideal is a
summand of a finite free module. Lift homogeneous generators of the
reduced ideal over the residue field. They generate modulo the maximal
ideal in each degree. Indeed, the coefficients of a polynomial reducing
to zero have a common factor in that maximal ideal, chosen among
the coefficients by total divisibility. Saturation permits division
by that factor within the ideal. Apply Nakayama's lemma in each degree
and dehomogenize.

For a maximal ideal \(\mathfrak m\subset S\) put
\(\mathfrak p=\mathfrak m\cap A\). Total divisibility and saturation
give \(I\cap\mathfrak p S=\mathfrak p I\). In the local ring of
the fiber the ideal is principal, since the curve remains smooth
after extending the ground field. A generator lifts to a generator
of \(I_{\mathfrak m}\), again by Nakayama. Thus the contraction is
invertible. Contraction commutes with localization on the overlap
by clearing denominators. For fractional ideals one first uses a
common multiplier on the overlap, then powers of the parameter on
the two charts. These powers are units on the overlap, so undoing
the changes of trivialization gives compatible extensions.
\source{\lean{\rtdir/Derivation/FrameExtension.lean}{48}{extendsAt_of_chartModels}.}

\subsection{The equations imposed by the lines}
Fix one curve and write \(U,V,W'\) for the rings on the two opens
and their intersection. We obtain these rings by taking integral
closures of \(\setC[z]\), \(\setC[z^{-1}]\) and
\(\setC[z,z^{-1}]\) in the function field. Since integral closure
commutes with localization, \(W'=U[1/z]=V[z]\).
Write \(FU\) for the scalar extension to \(F\), and similarly for
the other rings. Choose generators \(g_j\)
of the first ideal and dual elements \(g_j^*\) with
\(g_j^*g_l\in FU\) and \(\sum_j g_j^*g_j=1\). Use primes for the
second presentation. For a derivation \(X\) of \(F\) over \(\setC\)
fixing the curve coordinates, put
\[
 \theta_U(X)=\sum_j g_j^* Xg_j,\qquad
 \theta_V(X)-\theta_U(X)=
 \sum_{j,l} ((g'_j)^*g_l)\,X(g_l^*g'_j).
\]
The second identity follows by the product rule. Both cross products
on its right belong to \(FW'\). Project the difference onto the
coordinates of \(W'/(U+V)\) after scalar extension. Only finitely many
coordinates occur. Indeed, take generators of \(U\) over
\(\setC[z]\). Their Laurent multiples span \(W'\), and for each
generator \(g\) we have \(z^{-j}g\in V\) for all sufficiently large
\(j\). This leaves only finitely many negative powers modulo \(U+V\).
\source{\lean{\rtdir/CurveSections/LaurentBounds.lean}{96}{laurent_bounds}
and \lean{\rtdir/CurveSections/NormalizedCharts.lean}{37}{normalized_charts}.}

Each coordinate gives a regular closed form on \(F\).
For closedness note that
\[
 Xg_j^*+g_j^*\theta_U(X)=\sum_l g_l^*X(g_l g_j^*),\qquad
 Yg_j-g_j\theta_U(Y)=\sum_l g_lY(g_l^*g_j).
\]
These expressions lie in dual ideals. Multiply them, sum over \(j\)
and alternate in \(X,Y\). This gives \(d\theta_U(X,Y)\in FU\).
The analogous expression belongs to \(FV\), so projection kills
the curvature. A change of generators on one open contributes a
term regular on that open by the cross product formula. Thus we can
use the extensions over valuation rings in the same formula.
Expanding the cross products in curve coordinates gives a lift of
the projected form to each valuation ring, proving regularity.

At a complex point \(y\) of a product chart we take the product of
the \(m\) lines, one from each factor. Its connection coefficients
are sums by the product rule. We explain what we can evaluate at
\(y\). Individual fractional generators may have poles. Instead,
specialize the matrix of all products of a dual generator and a
generator, using both presentations. Its two diagonal blocks have
trace one, and all its two-by-two minors vanish. Thus it still has
rank one over the curve field. Factoring it as a column times a row
recovers the dual generators and generators on the fiber. The two
trace identities and the regularity of the cross products ensure
that they describe the same line on the overlap.

We need a single map
\begin{equation}\label{eq:constraints}
 \beta_y:\Der_{k_0}(\setC)\longrightarrow\setC^d
\end{equation}
whose kernel makes all the projected differences zero on all curves.
Here \(k_0\) is a countable algebraically closed field independent of
\(y\). It contains fields of definition for the curves, parameters
and marks. Expand each cross product as \(\sum_\nu a_\nu v_\nu\),
where the \(a_\nu\) belong to the base chart and the \(v_\nu\) are
functions on the curve overlap. Include fields of definition for
these finitely many functions in \(k_0\). The lift \(Y\) of a
derivation \(D\) over \(k_0\) fixing the curve coordinates then gives
\[
  Y\left(\sum_\nu y(a_\nu)v_\nu\right)=
       \sum_\nu D(y(a_\nu))v_\nu .
\]
This identifies the difference of the connection coefficients on
the fiber with the evaluation of the cross product formula.

An arbitrary rational expression for a basis form may have a pole at \(y\). On each smooth
chart take the absolute differentials given by the cross products.
Their relative images embed in the generic differentials by smoothness.
On the span of these images choose a linear section back to absolute
expressions on the chart, extending it linearly to the full space of
generic differentials. Apply this section to a fixed basis of the
\(d\) regular closed forms. All expressions for the projected forms
in that basis now hold on the chart up to sums of multiples of
\(dc\), \(c\in\setC\), by the exact sequence of differentials.
Include the finitely many such \(c\)'s in \(k_0\).
For \(D\in\Der_{k_0}(\setC)\) evaluate \(a\,db\) as
\(y(a)D(y(b))\) in each factor. The \(d\) sums of the evaluated
basis expressions give~\eqref{eq:constraints}.
\source{\lean{\rtdir/Derivation/CurveDifferential.lean}{26}{LineFrame.curve_differentials},
\lean{\rtdir/Derivation/SpecializedFrame.lean}{24}{specialized_frame}
and \lean{\rtdir/Derivation/SpecializedDerivative.lean}{21}{specialized_derivative}.}

\subsection{Sections and their derivatives}\label{sec:sections}
Twist the product line by a sufficiently large multiple of the
fiber over infinity. On the two opens the modules of sections are
then \(I_0,z^M I_\infty\). We need three facts about their intersection.
It is finite projective over the product chart, commutes with
specialization and maps onto the fiber at the mark. Its rank is
positive and depends only on the curve and twist.

Reduction modulo \(z\) gives both estimates we need. The quotient
\(U/zU\) is finite dimensional since \(U\) is finite over \(\setC[z]\).
Put \(L_h=U\cap z^hV\) for \(h\geq 0\). Reduction gives an injection
\[
             L_{h+1}/zL_h\ \lhook\joinrel\longrightarrow\ U/zU.
\]
Indeed, if \(zu\in L_{h+1}\) with \(u\in U\), then \(u\in z^hV\).
Also \(L_0=\setC\). Every valuation ring over \(\setC\) contains
\(z\) or \(z^{-1}\), hence contains \(U\) or \(V\) by integral
closedness. Their intersection \(U\cap V\) therefore lies in the
integral closure of \(\setC\), which is \(\setC\).
Induction now gives finite dimensionality of every \(L_h\).

For the second estimate, lift a basis of \(U/zU\) to \(U\) and
let \(B\) be its span. Choose \(h\) large enough that \(B\subset z^hV\).
Then \(W'=U+z^hV\). In fact, for \(u\in U\) and \(j>0\), write
\(u=b+zu'\) with \(b\in B\) and \(u'\in U\). Modulo \(z^hV\)
we can replace \(z^{-j}u\) by \(z^{1-j}u'\). Repeating leaves an
element of \(U\).
\source{\lean{\rtdir/CurveSections/FiniteRemainder.lean}{22}{finite_remainder},
\lean{\rtdir/CurveSections/BoundedPoles.lean}{49}{bounded_poles}
and \lean{\rtdir/CurveSections/LaurentSplit.lean}{24}{laurent_split}.}

\goodbreak
We use the same observation twice. Suppose \(I+J\) is projective
over the base ring. Split the addition map to write
\(x=p(x)+q(x)\) linearly, with \(p(x)\in J\) and \(q(x)\in I\).
Then \(p(I)\) and \(q(J)\) lie in \(I\cap J\). Thus
\[
             I\oplus J\longrightarrow I\cap J,\qquad
             (a,b)\longmapsto p(a)+q(b)
\]
retracts the diagonal inclusion.
\source{\lean{AFPublic/Shared/LinearAlgebra/ProjectiveIntersection.lean}{25}{Submodule.split_sum}
and \lean{AFPublic/Shared/LinearAlgebra/ProjectiveIntersection.lean}{48}{split_intersection}.}

First take \(I=U\) and \(J=z^lV\) over \(\setC\). Let \(R\)
be the product chart ring or a localization of it. Linear
disjointness lets us extend \(p,q\) linearly over the product field
on the span of \(I+J\). For \(x\in RI\cap RJ\), compute \(p(x)\)
using the expression in \(RI\) and \(q(x)\) using the one in \(RJ\).
Both belong to \(RL_l\), so \(RI\cap RJ=RL_l\).
\source{\lean{AFPublic/Shared/FieldTheory/LinearDisjointProjection.lean}{21}{extend_linearMap}
and \lean{\rtdir/CurveSections/ChartBound.lean}{50}{chart_bound}.}

Now take \(I=I_0\) and \(J=z^M I_\infty\) over \(R\). Choose \(l\)
so that \(z^{-l}g_j\in I_\infty\) for each first generator, by
clearing the poles of \((g'_i)^*g_j\). For \(M\ge h+l\) the first
generators are global sections. They generate the line at the
mark, so evaluation there is surjective. They also generate the overlap module,
so splitting their coefficients by \(W'=U+z^hV\) gives
\(I+J=I_0|_{W'}\). The same \(M\) works after enlarging \(R\),
and we take a common \(M\) over the finitely many product charts.
\source{\lean{\rtdir/CurveSections/FrameSplit.lean}{37}{uniform_frame_split}.}

All three modules are projective over \(R\), since each is a summand
of a finite sum of copies of its chart ring, itself free over \(R\).
The retraction gives projectivity of \(I\cap J\). For finiteness,
choose \(n\) so that \(z^{-n}g_j^*z^Mg'_i\) is regular on the
second open for all \(i,j\). Then \(g_j^*s\in RL_n\) for each
section \(s\). Thus \(s=\sum_j g_j(g_j^*s)\) lies in a fixed finite
submodule of \(I\). Interchanging the opens gives one in \(J\).
The retraction maps their direct sum onto \(I\cap J\).
\source{\lean{\rtdir/CurveSections/FrameBound.lean}{24}{frame_bound}
and \lean{AFPublic/Shared/LinearAlgebra/ProjectiveIntersection.lean}{60}{projective_intersection}.}

For any ideal \(\mathfrak m\) of \(R\) the same decomposition gives
\(\mathfrak m I\cap\mathfrak m J=\mathfrak m(I\cap J)\).
Two lifts agreeing modulo \(\mathfrak m\) on the overlap differ by
an element of \(\mathfrak m I+\mathfrak m J\). Correcting each lift
by its own summand gives a common lift. Hence the intersection
commutes with specialization. Clearing base denominators identifies
the generic section spaces, which proves the rank assertion.
\source{\lean{\rtdir/CurveSections/UniformSections.lean}{28}{uniform_sections},
\lean{\rtdir/CurveSections/IdealIntersection.lean}{21}{ideal_smul_intersection},
\lean{\rtdir/CurveSections/SectionSpecialization.lean}{25}{LineFrame.section_specialization}
and \lean{\rtdir/CurveSections/SectionSpan.lean}{63}{section_span}.}

Fix a product point \(y\). On each specialized curve let \(D\in\ker\beta_y\)
act on the coefficients, fixing \(z\) and the model over \(k_0\).
The resulting derivation \(Y\) preserves the two chart rings and
commutes with evaluation at the mark. By construction
\(\theta_V(Y)-\theta_U(Y)=a+b\) with \(a\in U\), \(b\in V\).
Put \(c=\theta_U(Y)+a=\theta_V(Y)-b\). Then
\[
                  s\longmapsto Ys-cs
\]
preserves the full space of sections. Indeed, in the first presentation
\[
 g_i^*(Ys-cs)=\sum_j (g_i^*g_j)Y(g_j^*s)-a(g_i^*s).
\]
On the other open use \(z^{-M}s\) and \(-b\), since \(Yz=0\).
In a local generator the operator has the form \(f\mapsto Yf+rf\)
with \(r\) regular. This last assertion follows by applying the
operator to the generator itself.
\source{\lean{\rtdir/Derivation/ProductConnection.lean}{111}{LineFrame.product_transition}
and \lean{\rtdir/CurveInterpolation/FixedProduct.lean}{25}{fixed_product_fiber}.}

\subsection{Evaluation at the mark and at moving samples}\label{sec:moving}
Fix one curve and write \(r\) for the rank. Since \(U\) is finite
over \(\setC[z]\), it has dimension one and every value of \(z\) is
taken at some point of the first open. Choose points
\(p_1,\dots,p_{r-1}\) there with \(z(p_l)=x_l\), and put \(p_0\) for
the mark. The values \(x_l\) are left free for now. On a fiber let
\(A\) record the values of a basis of sections at \(p_0,\dots,p_{r-1}\)
in local generators.
\source{\lean{\rtdir/Branch/NormalizedCurve.lean}{93}{MarkedFrames.Normalized.curve}.}

Enlarge \(k_0\) by the coefficients of integral equations of the
first chart generators over \(\setC[z]\), and let \(D\in\ker\beta_y\)
satisfy \(Dx_l=0\). The values of the generators at \(p_l\) are
roots of monic polynomials with coefficients in \(k_0[x_l]\), so
\(D\) kills them. Since
\(Y\) kills the generators, it commutes with evaluation at \(p_l\).
\source{\lean{\rtdir/Derivation/StableEvaluation.lean}{40}{commute_of_generators}
and \lean{\rtdir/CurveInterpolation/MovingVelocity.lean}{117}{LineFrame.moving_velocity}.}

We claim that \(A\) is invertible whenever all velocities of the
\(x_l\) can be prescribed in \(\ker\beta_y\). Let \(S_j\) be the
space of sections vanishing at \(p_0,\dots,p_j\). The mark imposes a
condition by global generation, so \(\dim S_0<r\). Suppose
\(S_j=S_{j-1}\neq0\) for some \(j\geq1\), and choose \(D\) with
\(Dx_l=\delta_{lj}\). The operator \(s\mapsto Ys-cs\) preserves
\(S_{j-1}\), since in a local generator it acts by \(Y\) plus a
regular function and \(Y\) commutes with evaluation at the earlier
points. The dual coordinates \(g_i^*s\) of \(s\in S_{j-1}\) generate
a nonzero ideal \(I\subseteq U\). The formula for
\(g_i^*(Ys-cs)\) in Section~\ref{sec:sections} shows that \(Y\) preserves \(I\).
Over a field of characteristic zero a derivation preserves the
minimal primes over a stable ideal. Since \(I\) vanishes at \(p_j\)
and \(U\) has dimension one, the maximal ideal of \(p_j\) is such a
minimal prime. Yet \(Y(z-x_j)=-1\), a contradiction. Hence each point
lowers the dimension, \(S_{r-1}=0\), and \(A\) is invertible.
\source{\lean{\rtdir/Derivation/StableIdeal.lean}{25}{minimalPrime_stable},
\lean{\rtdir/CurveSections/MovingRows.lean}{35}{LineFrame.vanishing_eq_zero}
and \lean{\rtdir/CurveSections/MovingRows.lean}{106}{LineFrame.rows_injective}.}

\subsection{From moving samples to a cover}
For each curve \(i\) and each \(1\le a\le d+1\) we choose values
\(x_{ail}\), \(1\le l<r_i\), all jointly algebraically independent
over \(k_0\). A block consists of the values with a common index
\(a\), across all curves.

The differentials \(dx_{ail}\) are linearly independent in
\(\Omega_{\setC/k_0}\). To see this, complete the values to a
transcendence basis. The corresponding partial derivatives extend to
\(\setC\) by separability and pick out the coefficients in any relation.
Thus we may assign arbitrary velocities to the \(dx_{ail}\) and
extend linearly to \(\Omega_{\setC/k_0}\). Composing this functional
with the universal differential gives the desired derivation \(D\).

For each \(y\), we claim that on at least one block we can still
prescribe all velocities with \(D\in\ker\beta_y\). Otherwise, for
each block \(a\) choose a missing vector and realize it by \(D_a\)
with zero velocities on all other blocks. The \(d+1\) vectors
\(\beta_y(D_a)\) in \(\setC^d\) satisfy a nontrivial linear relation.
Scale one nonzero coefficient to one. The same combination of the
\(D_a\) lies in \(\ker\beta_y\) and realizes the missing vector on
that block, a contradiction.
\source{\lean{\rtdir/Derivation/PrescribedValues.lean}{36}{AlgebraicIndependent.exists_derivation}
and \lean{\rtdir/Derivation/IndependentBlocks.lean}{22}{independent_blocks}.}

On this block the evaluation matrix of every curve is invertible on
the fiber at \(y\). Over the local ring at \(y\) the section module is
free. Choose a basis and trivialize the line at each sample. By base
change the determinant of the evaluation matrix is a unit. Cramer's
rule gives a section \(s_i\) with value one at the mark and zero at
the moving samples.

Over the product field the sections vanishing at the moving samples
form the line spanned by \(s_i\), since the evaluation matrix stays
invertible. The section therefore defines the same generic line on
every chart where the block works. We discard any block that works
nowhere.
\source{\lean{\rtdir/CurveInterpolation/FixedBasis.lean}{35}{fixed_basis}
and \lean{\rtdir/CurveInterpolation/MovingLocal.lean}{65}{movingLine_proportional}.}

For a nonzero section \(s_i\) of the generic line put
\[
 T_i=-\left.\frac{\partial_z s_i}{s_i}\right|_{P_i}
\]
in the fractional ideal description. A change of scale by a function
of the product variables leaves \(T_i\) unchanged. Locally at the mark
let \(g\) be the selected local generator lifted to the curve. Then
\(s_i/g\) is a unit there, since its value is one. Hence
\[
 T_i+\left.\frac{\partial_z g}{g}\right|_{P_i}
 =-\left.\frac{\partial_z(s_i/g)}{s_i/g}\right|_{P_i}
\]
is regular at the product point. The logarithmic derivative of \(g\)
is \(Z_iw_l/w_l\) for its selected entry. The vector with components
\(\sum_i\delta_j(u_i)T_i\) therefore differs from \(H_y\) by a regular
vector, by~\eqref{eq:h}.
We have produced a cover with at most \(d+1\leq m\) members.
Lemma~\ref{lem:cube} gives the contradiction and proves
Proposition~\ref{prop:regular}.
\source{\lean{\rtdir/CurveJets/RegularLog.lean}{27}{BaseJet.regular_log},
\lean{\rtdir/CurveJets/ProductLog.lean}{52}{MarkedFrames.common_correction},
\lean{\rtdir/CurveInterpolation/MovingLocal.lean}{77}{LineFrame.moving_local_system},
\lean{\rtdir/CurveInterpolation/MovingInterpolation.lean}{61}{CechCube.moving_interpolation},
\lean{\rtdir/CurveInterpolation/MovingCover.lean}{52}{moving_systems_cover}
and \lean{\lrdir/Skeleton/CurveInterpolation.lean}{52}{marked_covers_of_moving_samples}.}

\subsection{Passage to the two flags}\label{sec:passage}
We explain how to move the forms to the field of the first flag.
With \(U\) fixed, choose \(L\in\Gr_a(U)\) general, embed \(U/L\)
into the target vertex spaces and extend its arrows to a representation
\(W\). The image graph, the isomorphism onto the image, the quotient
arrows and the upper blocks are free parameters on a chart. The resulting
\(W\) is general on \(C(U,-)=0\). Indeed, on the joint determinant
divisor the general morphism has rank \(b\), so the construction
recovers a general pair. One can omit a target coordinate occurring
in the determinant to see that all other target coordinates remain
independent after fixing the general source. Thus \(F\) embeds in
a purely transcendental extension of the geometric flag field.

Pullback preserves independence by separability. A regular closed
form on \(L'(t_1,\dotsc,t_l)\) over the ground field comes from \(L'\).
For each variable separately its coefficient of \(dt_j\) must vanish,
since a rational differential on a projective line without poles is
zero. Closedness now says that the remaining coefficients in a basis
from \(L'\) have zero partial derivatives in every \(t_j\). Hence they
lie in \(L'\). Regularity descends by specializing the free variables
to zero successively, composing the resulting valuation with any
valuation on \(L'\).

It remains to change the constants. Write \(E\) for the flag field
inside \(K\), and put \(B=\overline{K_0}\). To identify \(EB\)
with the geometric flag field above, we must match the two general
sources. Both \(B\) and the coefficient field \(\setC\) of the fixed
divisor have transcendence degree the cardinality of the continuum
over \(\setQ\). The entries of \(U_0\) and those of \(U\) are
algebraically independent over \(\setQ\) in their respective fields.
We match transcendence bases containing these entries and extend to
algebraic closures. This identifies the fields and carries \(U_0\)
to \(U\).

The restrictions of \(\operatorname{Gal}(EB/E)\) to \(B\) have fixed
field \(B\cap E=K_0\). Suppose a family of vectors is independent
over \(K_0\) and conjugating the coefficients preserves its relations
over \(B\). Then the family is independent over \(B\). Indeed, in a
shortest nonzero relation we make one coefficient equal to one.
Subtracting any conjugate gives a shorter relation, hence zero.
All coefficients therefore lie in \(K_0\), a contradiction.

We use this observation twice. First, for \(c_i\in B\) independent
over \(K_0\), the columns \(\sigma\mapsto\sigma(c_i)\) are independent
over \(K_0\) by evaluation at the identity. Conjugation permutes the
rows, so the columns are independent over \(B\). Thus the rows span.
Second, independent forms on \(E/K_0\) remain independent over \(B\)
after pullback. Indeed, derivations extend by separability and kill
\(B\), so pullback is injective. Conjugation fixes the pulled-back
forms and acts only on the coefficients.
\source{\lean{AFPublic/Shared/FieldTheory/Galois/OrbitSpan.lean}{25}{linearIndependent_of_invariant_relations}
and \lean{\rtdir/Kaehler/ConstantIndependent.lean}{58}{independent_constant_extension}.}

Write a regular closed form on \(EB/B\) as \(\sum_i c_i\eta_i\)
with independent \(c_i\) as above and \(\eta_i\) defined over \(E\).
The row span expresses each pulled-back \(\eta_i\) as a linear
combination of conjugates. Hence it is regular and closed.
Closedness descends since the bracket of two lifted derivations
lifts their bracket.

For regularity, extend a valuation ring \(A\) of \(E\) containing
\(K_0\) to \(V\) in \(EB\). For \(x\in V\) choose \(a\in K_0\)
so that \(a+y\) is a unit for every conjugate \(y\) of \(x\) in \(V\).
Each excludes at most one value. Then all conjugates of \(1/(a+x)\)
and \(x/(a+x)\) belong to \(V\). The row span puts both fractions
in \(A[B]\). Thus we can clear the denominators of a lift over \(V\)
by a unit \(s=\sum_j b_j a_j\) with \(a_j\in A\) and \(b_j\in B\)
independent over \(K_0\). Now \(s\eta_i\) lies in the \(B\)-span of
forms from \(A\). Since pullback preserves independence, comparison
of coefficients gives a lift of every \(a_j\eta_i\) over \(A\).
Some \(a_j\) is a unit, so \(\eta_i\) itself lifts. Taking a basis
of the span of all the components over \(K_0\) gives at least as
many independent forms as we started with.
\source{\lean{\rtdir/Kaehler/ConstantClosed.lean}{46}{TensorClosed.of_lifts}
and \lean{\rtdir/Kaehler/RegularDescent.lean}{74}{ValuativelyRegular.of_constant_extension}.}

We get \(p=\dim\ker d\Phi\) forms from the first flag, with
\(d_s-p\leq k-1\). Dualizing the arrows and exchanging source and
target gives the second family on the other flag. The kernel in
the dual problem describes the annihilator of the image in \(W_0\).
This gives \(q\) and proves~\eqref{eq:degrees}.
\source{\lean{\lrdir/Skeleton/IncidenceDominance.lean}{99}{TerminalDivisorBounds.logRecovery},
\lean{\lrdir/Skeleton/LogRecovery.lean}{97}{LogRecovery.kaehler},
\lean{\lrdir/Skeleton/KaehlerRecovery.lean}{72}{KaehlerRecovery.flag}
and \lean{\rtdir/Kaehler/RationalDescent.lean}{85}{independent_regular_of_dominance}.}

\section{Traces over the partners}\label{sec:trace}

Return to the normal closure \(K\) and its field of constants \(K_0\).
Our task is to bound the smaller of \(p,q\). Recall the distinction
between the ranks \(t_1,t_2\) over \(K\) at one label and the sizes
\(p,q\) of families independent over \(K_0\). In this section we use
the other labels to pass from the former to the latter.

\subsection{Exterior traces}
Let \(\omega_{i,j}\) denote either \(\alpha_{i,l}\) or \(\beta_{i,h}\),
using the same choice at all labels \(i\). For any \(h>0\),
\begin{equation}\label{eq:exterior}
               \sum_{i=1}^n
               \omega_{i,1}\wedge\dotsb\wedge\omega_{i,h}=0 .
\end{equation}
Indeed, the sum is invariant under the partner permutations.
Its coefficients in rational coordinates on the marked chart are
therefore rational over \(K_0\). To see that each coefficient is zero,
single out one of its differentials \(dt\) and treat the other
coordinates as parameters. A nonzero rational differential \(r\,dt\)
has a pole somewhere on the projective line. At a place above such
a pole of order \(b\geq1\), the pullback has order
\(-eb+e-1<0\), where \(e\) is the ramification index. To apply this
calculation to an exterior form, lift the other coordinate derivations
to kill a local uniformizer. Together with differentiation in the
uniformizer these preserve the local ring, by separability of its
residue field over the parameter field. Alternation removes the
multiples of the uniformizer derivative used in adjusting the lifts.
Regularity contradicts the pole.

We will use the same test for a single exact differential.
Over an intermediate field \(L\), a linear combination with coefficients
in \(L\) of regular forms can equal \(df\) on \(\Der_L(K)\) only if
\(df\) vanishes there. Otherwise take \(1/f\) as part of a transcendence
basis over \(L\) and differentiate at a place over its zero. The
derivative of \(f\) has a pole.
\source{\lean{\lrdir/Skeleton/PartnerTrace.lean}{35}{rationalQuotient_of_fixed},
\lean{\rtdir/Derivation/RegularForm.lean}{51}{noExactForms_of_regular}
and the rational pole calculation of \cite{Lean}.}

\subsection{Why both flag families are needed}\label{sec:both-families}
For a collection of forms let its kernel mean the common kernel in
\(\Der_{K_0}(K)\). We recall a useful descent argument. Suppose \(W\)
is cut out by closed regular forms \(\theta_r\), and let
\(L=\{f\in K:Xf=0\text{ for all }X\in W\}\). Suppose a single nonzero row
\((c_l)_l\) over \(L\) gives simultaneous relations
\[
              \sum_l c_l\,\omega_{j,l}|_W=0\qquad\text{for every }j
\]
among regular closed forms. Then a single nonzero row over \(K_0\)
gives the same relations. We can impose \(\sum_l c_l=0\) as well
when the original row satisfies this equation.

Fix \(j\) and write \(\eta=\sum_l c_l\omega_{j,l}\).
We have \(W\subseteq V=\Der_L(K)\) by the definition of \(L\).
Choose a maximal subfamily of the \(\theta_r\) independent on \(V\).
Since \(\eta\) vanishes on their common kernel \(W\), we have
\(\eta=\sum_r b_r\theta_r\) on \(V\),
where the sum runs over the chosen basis. For \(X\in W\) and
\(Z\in V\), closedness gives \(X(\eta(Z))=\eta([X,Z])\), and likewise
for the \(\theta_r\). Subtracting gives \(\sum_r X(b_r)\theta_r(Z)=0\).
Thus \(b_r\in L\).

By Section~\ref{sec:parameters}, any \(K_0\)-derivation of \(L\)
extends to a derivation \(Y\) of \(K\). Since \(Y\) preserves \(L\),
we have \([Y,V]\subseteq V\). Differentiating the identity on \(V\)
and using closedness gives
\[
  \sum_l Y(c_l)\omega_{j,l}-\sum_r Y(b_r)\theta_r
    =d\Bigl(\sum_r b_r\theta_r(Y)-\eta(Y)\Bigr)\qquad\text{on }V .
\]
The coefficients on the left lie in \(L\), so the exact differential
test shows that this combination vanishes on \(V\).
Restricting to \(W\) shows that the row \((Y(c_l))_l\) satisfies all
the original relations, including the sum condition if imposed.

Choose a nonzero solution of least support and scale one entry to one.
Differentiating kills that entry, so the resulting row must be zero.
If some entry were transcendental over \(K_0\), we could include it
in a transcendence basis of \(L/K_0\) and differentiate it to one.
Thus all entries belong to \(K_0\), which is algebraically closed in \(K\).
\source{\lean{\rtdir/Derivation/NormalizerConstants.lean}{24}{exists_tangent_preserving}
and \lean{\rtdir/Derivation/MixedKernel.lean}{221}{exists_ground_relation}.}

Suppose both families are nonempty. Take any nonzero ground-field
combination \(\gamma_i\) of the \(\alpha_{i,l}\) using the same
coefficients at each label. Write \(W=\bigcap_i\ker\gamma_i\).
The space of rows \((\gamma_i(Y))_i\) is stable under every \(X\in W\),
since \(X(\gamma_i(Y))=\gamma_i([X,Y])\). A normalized row of least
nonempty support therefore has entries \(c_i\in L\). Its sum is zero
by~\eqref{eq:exterior}. Evaluating the mixed trace
\(\sum_i\gamma_i\wedge\beta_{i,h}=0\) on \(Y,X\) gives
\[
             \sum_i c_i\beta_{i,h}|_W=0 .
\]
Descend this relation to a nonzero row \(a\) over \(K_0\) of sum
zero. Choose \(i,j\) with \(a_i\ne a_j\). Fix \(X\in W\) and put
\(x_l=\beta_{l,h}(X)\). Since partner permutations preserve \(W\),
we have \(\sum_l a_l x_{\pi(l)}=0\) for every permutation \(\pi\).
Subtracting the equation for \(\pi\circ(i\,j)\) gives
\[
              (a_i-a_j)(x_{\pi(i)}-x_{\pi(j)})=0 .
\]
Hence all entries of \(x\) agree. Their sum is zero by~\eqref{eq:exterior},
so each vanishes.

We have shown that every form in the second family vanishes on
\(W\). Applying the same argument to a single form in that family
shows that every form in the first family vanishes on \(W\) as well.
Thus the \(n\) forms \(\gamma_i\) have the same common kernel as
all the forms together.
\source{\lean{AFPublic/Shared/LinearAlgebra/SymmetricMixedTrace.lean}{33}{Fintype.eq_zero_of_permuted_sum},
\lean{\rtdir/Derivation/MixedKernel.lean}{184}{vanishes_on_mixed_kernel}
and \lean{\rtdir/Derivation/DoubleMixed.lean}{69}{MixedForms.detect}.}

We can now bound the rank \(\defin{d}\) of the entire collection
over \(K\) by counting partners. Take \(\gamma_i=\alpha_{i,1}\).
The map
\[
  X\longmapsto
  \bigl(\alpha_{1,1}(X),\dotsc,\alpha_{n,1}(X)\bigr)
\]
has rank \(d\), and its image lies in the hyperplane
\(x_1+\dotsb+x_n=0\) by~\eqref{eq:exterior}.
On the other hand, the two families at one partner already have
joint rank \(t_1+t_2\). Hence
\begin{equation}\label{eq:partner-rank}
                    t_1+t_2\leq d\leq n-1 .
\end{equation}
In particular, when \(t_1\leq t_2\), the rank of the first family
over all partners is at least \(2t_1\).
\source{\lean{\lrdir/Skeleton/OrderedForms.lean}{59}{ordered_rank_lt_partner_count}.}

\subsection{Counting by interpolation in rank one}\label{sec:rankone}
How can we bound the number of forms if we only know their rank
over \(K\)? In rank one each partner gives a single direction.
Differentiating the trace identity lets us separate these directions
one at a time. We give the argument here to explain the role of
higher derivatives in the general proof.

\begin{lemma}\label{lem:rankone}
If \(p,q>0\) and \(t_1=1\), then \(n\geq3\) and
\[
                        p\leq\binom{n-1}{2}.
\]
\end{lemma}
\begin{proof}
Put \(\omega_i=\alpha_{i,1}\). At partner \(i\) we can write
\[
       \boldsymbol\alpha_i=(\alpha_{i,1},\dotsc,\alpha_{i,p})
                   =\omega_i f_i,\qquad f_i\in K^p ,
\]
where the first entry of \(f_i\) is one. No two \(\omega_i\) are
proportional. Otherwise all would be proportional by symmetry,
whereas~\eqref{eq:partner-rank} gives \(2\leq d\leq n-1\).
This also proves \(n\geq3\).

Choose the commuting partial derivatives \(\partial_1,\dotsc,\partial_D\)
associated with a transcendence basis of \(K/K_0\).
Starting with \(S_{-1}=0\), let \(S_r\subseteq K^p\) be the span of
all rows \(f_i\) and their derivatives of orders at most \(r\).
These spaces eventually fill \(K^p\). Otherwise their union is a
proper subspace stable under all partial derivatives. By the
least-support argument in Section~\ref{sec:chart-rank}, it admits
a nonzero relation over the joint constants. These are precisely
\(K_0\), since \(K_0\) is relatively algebraically closed in \(K\).
The relation on \(f_i\) contradicts independence of the forms at
partner \(i\) over \(K_0\).

We count the new rows at order \(r\) modulo \(S_{r-1}\).
In the coordinate basis define a tensor with values in \(S_r/S_{r-1}\)
by the array
\begin{align*}
 T_i(j_0,\dotsc,j_r)
 &=\bigl[\partial_{j_1}\dotsm\partial_{j_r}
               (\boldsymbol\alpha_i(\partial_{j_0}))\bigr]\\
 &=\omega_i(\partial_{j_0})
                 \bigl[\partial_{j_1}\dotsm\partial_{j_r}f_i\bigr].
\end{align*}
The product rule gives the second line, since every derivative
falling on the scalar leaves fewer than \(r\) derivatives on \(f_i\).
The first line is symmetric in all indices by closedness and
commutativity. Hence \(T_i\) vanishes whenever any argument lies
in \(\ker\omega_i\). It follows that
\[
         T_i=v_i\otimes\omega_i^{\otimes(r+1)},\qquad
         \sum_i v_i\otimes\omega_i^{\otimes(r+1)}=0 ,
\]
where the sum vanishes by differentiating
\(\sum_i\boldsymbol\alpha_i=0\). The vectors \(v_i\) span
\(S_r/S_{r-1}\), as we see by taking the first argument of \(T_i\)
to have \(\omega_i\)-value one and varying the others.

Any \(b=\min(n,r+2)\) of the powers
\(\omega_i^{\otimes(r+1)}\) are independent. To isolate one of the
\(b\) forms, choose for each of the other \(b-1\) forms a vector
in its kernel on which the chosen form is nonzero. We have
\(r+1\) slots, so we can fill the remaining slots by any vectors
on which the chosen form is nonzero. Evaluating the tensor relation
on these vectors expresses the chosen \(v_i\) in terms of the
\(n-b\) vectors outside our selection. Thus
\[
        \dim(S_r/S_{r-1})\leq\max(0,n-r-2).
\]
Since the rows eventually span \(K^p\), summing these inequalities
gives \(p\leq\sum_{j=1}^{n-2} j=\binom{n-1}{2}\).
\end{proof}

For instance, with five partners we can gain at most three rows
at order zero, two at order one and one at order two. All higher
derivatives lie in the span of these six rows.
In higher rank we must separate whole spaces of forms.
We will replace the product of linear factors by an exterior product.
For this to work we need enough independent factors. We first choose
directions of differentiation in which we can guarantee this.

\subsection{Selecting two consecutive rank drops}\label{sec:frame}
Suppose \(t_1\leq t_2\). Restrict the derivations to the common
kernel of the forms \(\alpha_{i,l}\) at \(h\) labels. By symmetry
the rank \(d_h\) of all the \(\alpha_{i,l}\) on these directions
depends only on \(h\). We have \(d_0=d\) and \(d_n=0\). Each
drop \(d_h-d_{h+1}\) is the rank at one more label, since we
restrict to its kernel and leave the common kernel unchanged.

Choose the largest \(h<n\) with \(d_h>0\) and
\(s=d_h-d_{h+1}\leq d_h/2\). We can start at \(h=0\) since
\(2t_1\leq d\) by~\eqref{eq:partner-rank}. Now
\(d_{h+1}=d_h-s\geq s\) is still positive, so another label
remains. By maximality the next drop \(a=d_{h+1}-d_{h+2}\) satisfies
\[
                        2a>d_{h+1}\geq s .
\]
\source{\lean{AFPublic/Shared/LinearAlgebra/RankStep.lean}{28}{exists_rank_step}.}

Keep the restriction at \(h\) labels. Their terms disappear from~\eqref{eq:exterior}.
Let \(W_i\) be the kernel of the first family at each remaining
label and let \(C=\bigcap_i W_i\). Then \(W_i\) has codimension
\(s\), and \(W_i\cap W_j\) has codimension \(s+a\) for \(i\ne j\).
Since \(a>0\), we have \(C\subsetneq W_i\). By Section~\ref{sec:both-families},
every nonzero ground-field combination is therefore detected at
some remaining label on \(W_i\).

Let \(T\) be the space generated by the \(W_i\)'s under sums and
Lie brackets. Closedness of the forms ensures that each \(W_i\)
and the space of restricted directions are closed under brackets.
In particular, \(T\) lies in the restricted directions.
Choose a basis of the span of the \(\alpha_{i,l}\) on \(T\)
from among these forms. They cut out \(C\) in \(T\). Complete
them to a coframe on \(T\) with exact differentials.
The dual vector fields commute, since the coframe is closed.
Take the \(m=\dim(T/C)\) fields dual to the first group as a transverse
frame \(\partial_1,\dotsc,\partial_m\). They normalize \(C\).
In this frame the remaining forms give maps
\[
            b_i:K^m\longrightarrow K^p,\qquad
            X\longmapsto(\alpha_{i,l}(X))_{l=1}^p .
\]
We need two properties of the kernels of the \(b_i\)'s.
First we count how many suffice to span their sum. In \(T\)
the codimensions of \(W_i\) and \(W_i\cap W_j\) decrease by
the same amount. They become \(u=s-\operatorname{codim} T\)
and \(u+a\), respectively. Thus the sum of two kernels \(W_i+W_j\)
has codimension \(u-a\) in \(T\), and \(a\leq u<2a\).

Until we reach the full sum, some \(W_j\) increases its dimension.
By symmetry the dimension depends only on the number of labels,
so adding any new label increases it. Thus we need at most
\(u-a\) more labels. This is where we use \(s<2a\). It gives
\(u-a+2\leq a+1\), so any \(a+1\) kernels span the full sum.
Passing to \(T/C\) preserves sums and sends \(W_i\) to \(\ker b_i\).
\source{\lean{AFPublic/Shared/LinearAlgebra/LabelKernels.lean}{81}{labelSum_eq_of_pair_ranks}
and \lean{\rtdir/Derivation/TraceFrame.lean}{116}{geometry_of_kernel_ranks}.}

Second, we show that the kernels generate all frame directions
under sums and brackets. We will use the following observation
twice. For any space \(V\) of vector fields, its \defin{normalizer}
inside \(V\) is
\[
        \mathcal N(V)=\{X\in V:[X,V]\subseteq V\}.
\]
It is a \(K\)-space since \([fX,Y]=f[X,Y]-Y(f)X\), and the
Jacobi identity shows that it is closed under brackets.

Write \(H\) for the span of the frame, so \(T=C\oplus H\).
Let \(B\) be the smallest subspace of \(H\) closed under brackets
and containing every \(H\cap W_i\). Put \(V=C+B\). We have
\(W_i=C\oplus(H\cap W_i)\subseteq V\). For \(X\in H\cap W_i\),
\[
             [X,C]\subseteq W_i,\qquad [X,B]\subseteq B .
\]
Thus \(X\in \mathcal N(V)\), so \(B\subseteq \mathcal N(V)\) by minimality.
It follows that \(V\) is closed under brackets, since \(C\) is.
Hence \(V=T\) by the choice of \(T\), and \(B=H\) as required.
\source{\lean{\rtdir/Derivation/TransverseBracket.lean}{45}{exists_involutive_normalizer},
\lean{\rtdir/Derivation/TransverseBracket.lean}{63}{sup_of_generators}
and \lean{\rtdir/Derivation/TransverseBracket.lean}{91}{transverse_bracket}.}

How many directions do we still need? On \(T\) the forms at the
discarded labels vanish, and the remaining forms have common kernel
\(C\). Hence \(m=\dim(T/C)\) is their rank on \(T\). Restriction
can only decrease rank, so~\eqref{eq:partner-rank} gives
\[
                       m\leq d\leq n-1 .
\]
We can therefore use \(\defin{v}\coloneqq k-1\) as a common bound
for the numbers of directions and remaining labels.
\source{\lean{\lrdir/Skeleton/FrozenTrace.lean}{67}{card_le_of_ordered_rank_bound} and
\lean{\lrdir/Skeleton/TraceRestriction.lean}{156}{card_le_of_symmetric_kernels_bound}.}

\subsection{A differential system of bounded rank}\label{sec:system}
We now need a replacement for the tensor powers in
Lemma~\ref{lem:rankone}. We introduce a formal primitive \(e_i\)
for each row of forms \(b_i\) and impose the trace identities on
their derivatives. We use two conditions on the first derivatives
to show that only finitely many derivatives are independent. We then pass to a limit of differential fields to
obtain a bound independent of the coefficients.

Let \(\mathcal D\) be the ring generated by \(K\) and the commuting
frame derivations, with \(\partial_j f=f\partial_j+\partial_j(f)\).
For the \(r\) remaining labels we form the left module \(M\)
on generators \(e_i\) with relations
\begin{equation}\label{eq:relations}
 \sum_i e_i=0,\qquad Xe_i=0\quad(X\in\ker b_i),\qquad
 \sum_i de_i\wedge b_i^*\eta=0
 \quad(\eta\in\textstyle\bigwedge^h(K^p)^*,\ 0\leq h<a).
\end{equation}
Here \(de_i\) is the row with entries \(\partial_j e_i\).
We take the coordinate equations of the last relation, with scalar
coefficients on the left.

\begin{lemma}\label{lem:symbol}
There is a function \(R(v)\) bounding \(\dim_K M\) independently of
the entries of the \(b_i\)'s and of \(p\).
\end{lemma}
\begin{proof}
For every set \(S\) of labels, at least one of the following
holds in \(M\).
\begin{enumerate}
\item[(i)] The first derivatives of the \(e_j\) with \(j\notin S\)
span all the first derivatives over \(K\).
\item[(ii)] The vector fields \(X\) satisfying \(Xe_i=0\) for
some \(i\in S\) generate the whole frame span under linear
combinations over \(K\) and brackets.
\end{enumerate}
For \(|S|\geq a+1\) we have (ii). Indeed, these fields include
the kernels at the labels in \(S\), which span the sum of all
kernels. These generate the frame span under brackets and linear
combinations by Section~\ref{sec:frame}.

Suppose \(|S|\leq a\). To prove (i), take a \(K\)-linear functional
on \(M\) vanishing on the first derivatives outside \(S\).
Apply it to the rows \(de_i\), obtaining covectors \(\ell_i\) on \(K^m\).
For \(q<a\) and covectors \(f_j\) on \(K^p\), the last
relation in~\eqref{eq:relations} gives
\[
  \sum_{i\in S}\ell_i\wedge(f_1 b_i-w_1)\wedge\dotsb
                       \wedge(f_q b_i-w_q)=0
\]
when all \(w_j=0\). It holds for arbitrary covectors \(w_j\) on
\(K^m\) as well. Expand the product and pull the fixed factors
out of each sum, leaving a trace of smaller degree.

If \(\ell_i\ne0\), take \(q=|S|-1<a\) and index the factors
by \(j\in S\setminus\{i\}\). Set \(w_j=f_j b_j\).
Only the \(i\)-th summand remains, and we can make it nonzero. Indeed, \(b_i-b_j\) has rank at least \(a\), since
\((b_i,b_i-b_j)\) has rank \(u+a\) and \(b_i\) has rank \(u\).
Starting with \(\ell_i\), we can therefore choose each
\(f_j(b_i-b_j)\) outside the span of the preceding covectors.
This contradiction gives \(\ell_i=0\) for every \(i\), proving (i).
\source{\lean{\rtdir/TraceModuleDeterminants.lean}{157}{firstDerivative_mem_of_small_support}
and \lean{\rtdir/TraceModuleDirect.lean}{74}{alternatives_of_trace}.}

We now prove finite dimensionality for any differential module
with \(r\) generators satisfying (i) or (ii) for every \(S\).
Both conditions pass to differential quotients. In a quotient
\(Q\), take \(S=\{i:e_i\ne0\text{ in }Q\}\) and induct on
\(|S|\). In case (i) all first derivatives vanish, so the
\(e_i\)'s span \(Q\) over \(K\). In case (ii) induction gives
\[
           \dim_K(Q/\mathcal D e_i)<\infty\qquad(i\in S).
\]
Fix \(i\in S\) and a vector field \(X\) with \(Xe_i=0\).
Take the span \(U\) of the \(e_j\)'s and finitely many lifts of
a basis of \(Q/\mathcal D e_i\). Modulo \(U\), the derivatives
under \(X\) of a basis of \(U\) involve only derivatives of \(e_i\)
up to some order \(c\). Adjoin all these derivatives through
order \(c\) to \(U\). Now \(XU\subseteq U\), since \(Xe_i=0\)
and commuting \(X\) past a frame derivative contributes a vector field.
\source{\lean{\rtdir/TraceModuleOrbits.lean}{210}{adapted}.}

For any such finite-dimensional generating space \(U\), let
\(F_d\) be the span of its derivatives through order \(d\).
Every vector field \(Y\) in the frame span induces a shift
\(\bar Y\) from \(F_d/F_{d-1}\) to \(F_{d+1}/F_d\), for \(d\geq1\).
The shifts are \(K\)-linear and commute, since derivatives of
coefficients and commutators contribute only lower order terms.
On the product of the successive quotients, the fields for which
\(\bar Y\) is nilpotent therefore form a \(K\)-subspace \(V\).
Indeed, a sufficiently high power of a sum of two commuting
nilpotents vanishes by the binomial theorem.

We claim that \(V\) is independent of \(U\). Nilpotence means
that for some \(k\geq1\) we have
\[
                   Y^k F_{d+1}\subseteq F_{d+k}\qquad(d\geq0).
\]
Each application saves one derivative. For another choice \(G\)
of filtration, we have \(G_d\subseteq F_{d+c}\) and
\(F_d\subseteq G_{d+c}\) for some \(c\), by expressing the two
finite generating sets in terms of one another. We apply the
inclusion \(2c+1\) times. Changing filtration at both ends costs
at most \(2c\) derivatives, so we still save one.
\source{\lean{\rtdir/TraceModuleGraded.lean}{241}{Slow.transfer}.}

Return to the choice with \(XU\subseteq U\). Again by commuting
\(X\) past the frame derivatives we get \(XF_d\subseteq F_d\).
Hence \(X\in V\), and \(X\) acts in degree zero on the successive
quotients. Call this additive action \(A\). For \(Y\in V\), put
\(B=\bar Y\) and \(Z=\overline{[X,Y]}\). Then \(Z=AB-BA\)
commutes with \(B\). We claim that \(Z\) is nilpotent.
Starting with \(B^h=0\), we decrease the exponent of \(B\).
If \(B^s Z^t=0\) with \(s>0\), then
\[
      0=Z^t(AB^s-B^sA)Z^t=sB^{s-1}Z^{2t+1}.
\]
Since the characteristic is zero, this proves the claim by induction.
\source{\lean{\rtdir/TraceModuleGraded.lean}{28}{nilpotent_commutator}
and \lean{\rtdir/TraceModuleDirect.lean}{33}{normalizes}.}

Thus every field killing some \(e_i\) with \(i\in S\) lies
in \(\mathcal N(V)\). By (ii) and closure under brackets, every
frame direction belongs to \(V\). Choose \(k_j\geq1\) giving the
saving above for \(\partial_j\), and take \(U\) to be the span
of the original generators. Every derivative of order
\(1+\sum_j k_j\) contains more than \(k_j\) copies of some
\(\partial_j\). Since the frame derivatives commute, we can apply
\(\partial_j^{k_j}\) last and save one derivative.
Thus \(F_{\sum_j k_j}\) is stable under every derivative and
equals \(Q\). This finishes the induction.
\source{\lean{\rtdir/TraceModuleOrbits.lean}{90}{finite_of_slow},
\lean{\rtdir/TraceModuleDirect.lean}{177}{finite_of_alternatives}
and \lean{\rtdir/TraceModuleDirect.lean}{199}{finite_of_trace}.}

It remains to make the bound uniform. Suppose that for fixed
\(m,r\) we have such modules \(M_t\) over differential fields \(K_t\)
with \(\dim_{K_t}M_t>t\) for \(t=1,2,\ldots\). We will construct
a module satisfying the same alternatives. A finite basis of this
module will give a spanning list in \(M_t\) for arbitrarily large \(t\).

Fix a nonprincipal ultrafilter on the positive integers. We say
that a property holds \defin{almost everywhere} if its set of
indices belongs to the ultrafilter. In particular, we can discard
finitely many indices. Finitely many such properties
hold simultaneously almost everywhere. For any property, either
it or its negation holds almost everywhere.

Let \(K\) be the field of sequences \(c_t\in K_t\) modulo equality
almost everywhere. We invert a nonzero class by taking reciprocals
where defined. The characteristic is zero, and the commuting frame
derivations act term by term. They remain independent. Indeed, if
a linear combination has a nonzero coefficient in \(K\), then almost
everywhere we can choose \(c_t\) on which the corresponding vector
field is nonzero.
\source{\lean{\rtdir/TraceFieldLimit.lean}{43}{exists_field}
and \lean{\rtdir/TraceFieldLimit.lean}{196}{independent}.}

Form a differential module on \(e_1,\ldots,e_r\) over \(K\).
Declare a finite expression
\[
                  \sum_{i,\alpha} c_{i,\alpha}\partial^\alpha e_i
\]
to be zero if it vanishes in \(M_t\) almost everywhere after
we choose representatives for its coefficients. Since the sum is
finite, the choice is immaterial. These relations are closed under
addition, scalar multiplication and differentiation.

For each \(S\), one of (i) and (ii) holds almost everywhere.
In case (i) we take sequences of the coefficients expressing the
first derivatives in terms of those outside \(S\). This gives (i)
over \(K\).
\source{\lean{\rtdir/TraceRelationLimit.lean}{113}{mem_span}.}

In case (ii), let \(W\subseteq K^m\) be a subspace closed under brackets
and contain every field killing some \(e_i\) with \(i\in S\).
Write \(W\) as the kernel of a matrix. Representatives of its
entries give kernels \(W_t\subseteq K_t^m\). A sequence of vectors
represents an element of \(W\) precisely when it belongs to \(W_t\)
almost everywhere. Suppose that almost everywhere we could choose
\(X_t,Y_t\in W_t\) with \([X_t,Y_t]\notin W_t\). We would then have
\(X,Y\in W\) with \([X,Y]\notin W\), since the bracket uses only
field operations and the frame derivations. Thus \(W_t\) is closed
under brackets almost everywhere.
The same argument for each \(i\in S\) shows that almost everywhere
\(W_t\) contains every field killing \(e_i\). Hence \(W_t=K_t^m\)
almost everywhere, so \(W=K^m\).
\source{\lean{\rtdir/TraceFieldLimit.lean}{151}{subspaces}
and \lean{\rtdir/TraceRelationLimit.lean}{186}{generates}.}

By the induction above the resulting module has a finite basis.
Choose expressions for its basis vectors and write the generators
and all first derivatives of the basis vectors in this basis.
These finitely many identities hold simultaneously in \(M_t\)
for arbitrarily large \(t\). There the corresponding vectors span a space
containing the generators and closed under differentiation by
the product rule. Hence they span \(M_t\), contradicting
\(\dim_{K_t}M_t>t\) once \(t\) exceeds the size of the basis. We take \(\defin{R(v)}\) to be the maximum
of the bounds for \(m,r\leq v\).
\end{proof}
\source{\lean{\rtdir/TraceModuleDirect.lean}{128}{span_top},
\lean{\rtdir/TraceCompactness.lean}{75}{exists_rank_bound}
and \lean{\rtdir/TraceCompactness.lean}{111}{exists_trace_bound}.}

\subsection{Counting the forms}
Suppose \(r\) labels remain. Give \(K^r\oplus K^p\) the operators
\[
 \nabla_j(x,y)=\left(\partial_j x,\
   \partial_j y+\sum_i x_i b_i(\partial_j)\right).
\]
Closedness makes them commute. Map \(e_i\) to
\((\epsilon_i-r^{-1}\mathbf1,0)\), where the \(\epsilon_i\)'s are
coordinate vectors. These images sum to zero. Their derivatives are
\((0,b_i(\partial_j))\) by the degree-one trace. The remaining
relations in~\eqref{eq:relations} follow from the kernel condition
and the higher exterior traces. Hence the image of \(M\) contains
the rows in the second summand and all their successive derivatives.

Suppose the rows and their derivatives span a proper subspace of
\(K^p\). Its annihilator is stable under the frame. It is also
stable under \(C\). Indeed, closedness gives
\(X(\alpha_{i,l}(\partial_j))=\alpha_{i,l}([X,\partial_j])=0\)
for \(X\in C\), and \([C,\partial_j]\subseteq C\) extends this
to every successive derivative. The least-support argument
of Section~\ref{sec:chart-rank} gives a nonzero relation with
coefficients constant on \(T\). On any one \(W_i\) it gives
a simultaneous relation for all remaining labels. Descent gives
such a relation over \(K_0\), contradicting detection on \(W_i\).
Hence \(p\leq\dim_K M\leq R(v)\).
\source{\lean{\rtdir/TraceVectors.lean}{30}{exists_trace_vectors},
\lean{\lrdir/Skeleton/TraceRestriction.lean}{39}{exists_joint_relation}
and \lean{\rtdir/TraceImage.lean}{45}{card_le_trace_finrank_of_closed_forms}.}

\begin{proof}[Proof of Proposition~\ref{prop:min}]
When both families are nonempty, we have bounded \(p\) by
\(R(k-1)\) if \(t_1\leq t_2\), and by symmetry \(q\) if
\(t_2\leq t_1\). Hence \(\min(p,q)\leq R(k-1)\) in either order,
also when a family is empty. Combining~\eqref{eq:degrees} with
the case set aside in Section~\ref{sec:flags} gives
\[
   \min(d_s,d_t)\leq\max\left\{1+\binom{k-1}{2},\ k-1+R(k-1)\right\} .\qedhere
\]
\end{proof}
\source{\lean{\lrdir/Skeleton/OrderedForms.lean}{128}{min_card_le_of_partner_bound},
\lean{\lrdir/Skeleton/FormRecovery.lean}{63}{minDegree_le_of_trace_bound} and
\lean{\lrdir/EhrhartPolynomials.lean}{120}{reducedMinDegreeBoundAboveThree}.}

\section{Completion of the proof}\label{sec:finish}

\subsection{The smaller degree at low coefficients}
We explain why \(C=2\) works in Section~\ref{sec:transfer} whenever
\(k\leq3\). Take a reduced pair and write \(s=a+b\), \(t=b+c\)
using the kernel, image and cokernel of a nonzero morphism at a
general point of a component of the determinant divisor. As in
Section~\ref{sec:chart-rank}, we have \(\ext(a,b)=\ext(b,c)=0\).
Here \(b\ne0\) and at least one of \(a,c\) is nonzero, since
\(s=t\) would give \(E(s,s)=0\).

Fix general representations \(A,B,D\) of dimensions \(a,b,c\).
Independently vary the two extensions
\[
  0\to A\to U\to B\to0,\qquad 0\to B\to W\to D\to0 .
\]
Since \(U\to B\to W\) is nonzero, \(C(U,W)=0\) for all extension
classes. In dual bases the two families of evaluation vectors thus
span orthogonal subspaces of \(\setC^k\). By the extension rank
calculation in~\cite{Lean} both have dimension at least one.
The source contributes at least two if \(a\ne0\), the target at
least two if \(c\ne0\). Thus \(k\geq3\), and \(k\geq4\) if both are nonzero.
\source{\lean{\lrdir/Skeleton/NumericalThreeInterior.lean}{31}{coeff_bounds_of_reduced_common_image}
and \lean{\lrdir/Skeleton/NumericalTwo.lean}{40}{three_le_coeff_of_reduced}.}

Thus \(k=3\) and the two dimensions are comparable. Reversing the
arrows and exchanging \(s,t\) if necessary, we may assume \(s\leq t\).
Write \(d=d_s\). On the extension chart the connecting map gives a
polynomial matrix \(M\) of size
\(d\times(d-1)\) vanishing at the split extension. Its signed maximal
minors have constant gcd and lie in the restricted level-one system.
This system has dimension at most two since a nonzero section restricts
to zero.

We claim that the minors are linearly independent. A constant relation
\(v\) gives \(\det(v\mid M)=0\), so \(v=Mx\) for a unique \(x\) over
the fraction field. By Cramer's rule the reduced denominators of \(x\)
divide the gcd of the maximal minors, so \(x\) is polynomial.
At the split extension this gives \(v=0\). Hence \(d\leq2\).
\source{\lean{\lrdir/Skeleton/NumericalThree.lean}{84}{connecting_certificate_three}
and \lean{\lrdir/Skeleton/NumericalThreeConnectingCertificate.lean}{88}{AffineConnectingCertificate.degree_le}.}

\subsection{Induction on the coefficient}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
If \(k=0\), saturation gives the zero function on all positive
integers. For \(k>0\) we prove by strong induction on \(k\) that the
dimensions of the LR polytopes are bounded. Choose a common bound
\(D\) for the finitely many smaller positive coefficients, taking
\(D=0\) if \(k=1\).

On reduced pairs with the LR realization property and the two open
conditions we have a bound \(C\) on \(\min(d_s,d_t)\). For \(k\leq3\)
we just proved this, and for \(k\geq4\) it is
Proposition~\ref{prop:min}. Section~\ref{sec:transfer} now gives a
bound \(B\) on \(d_s\) for stable negative three-arm pairs of
coefficient \(k\). Proposition~\ref{prop:tree} gives the desired bound
\((k-1)\max\{1,D,B\}\) on the dimension.

By Proposition~\ref{prop:compression}, only finitely many functions
on the positive integers occur for this \(k\). Two rational polynomials
agreeing on these integers are equal, since a nonzero polynomial has
only finitely many roots. This proves the theorem.
\end{proof}
\source{\lean{\lrdir/Skeleton/Saturation.lean}{100}{lrStretch_eq_of_le_one},
\lean{\lrdir/Skeleton/NumericalThree.lean}{99}{reduced_coefficient_three_minDegree},
\lean{\lrdir/Skeleton/ProfileTerminal.lean}{86}{ReducedMinDegreeBoundAboveThree.all} and
\lean{\lrdir/EhrhartPolynomials.lean}{100}{finite_lrStretch_of_reduced_min}.}

\subsection*{Scope of the formal result}
The formal proof works first with the counting functions. By
\eqref{eq:count} it also applies directly to the lattice counts of
the LR polytopes, in any admissible number of rows. Polynomiality
is needed only to identify every stretching function with a polynomial.
The finiteness statement about polynomials in Theorem~\ref{thm:main}
uses just the injectivity of evaluation.

{\raggedright The three corresponding declarations in~\cite{Lean} are
\lean{\lrdir/EhrhartPolynomials.lean}{127}{finite_lrStretch},
\lean{\lrdir/EhrhartPolynomials.lean}{139}{finite_lrPolytopeEhrhartPolynomials}
and \lean{\lrdir/EhrhartPolynomials.lean}{134}{finite_lrEhrhartPolynomials}. \par}
All three depend only on
propositional extensionality, classical choice and quotient soundness
in Lean. In particular this argument avoids two separate assertions
in an earlier approach, a general degree transfer bound and a bound
on the smaller degree for all stable negative pairs. We use the
covering property inherited from three arms for the first estimate
and impose the reduced-pair and open conditions for the second.

Lean uses the proof of Proposition~\ref{prop:regular} in
Sections~\ref{sec:product}--\ref{sec:curves} and the general
differential system in Section~\ref{sec:system}. The shorter
Hodge argument and the explicit bound in Lemma~\ref{lem:rankone}
are separate arguments that we have not formalized.

\end{document}